\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cN}{\mathcal N}
\newcommand{\cU}{\mathcal U}
\newcommand{\cG}{\mathcal G}
\newcommand{\cF}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\PFR}{\textup{(P)}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\KL}{D}
\newcommand{\cL}{\mathcal L}

\hypersetup{pdftitle={Gaussian Norms, Entropy and the Polynomial Freiman-Ruzsa Conjecture}}
\begin{document}

\title[Gaussian norms and entropy]{Gaussian Norms, Entropy and the Polynomial Freiman--Ruzsa Conjecture}
\date{Preprint, 28 December 2026}
\begin{abstract}
Testing finitely supported functions on discrete abelian groups
against images of lattice Gaussians gives a multiplicative norm.
On finite abelian groups the norm is Fourier invariant for
nonnegative functions with nonnegative transform. Its logarithmic
loss on unit vectors is \(O(U\log(2+U))\), where \(U\) is the
Shannon uncertainty excess. Subtracting half the Shannon entropy
from the convex corner entropy of the Gaussian tests defines
a functional \(L\) on probability laws on finite abelian groups.
It is additive on independent
products and satisfies \(|L(X)-L(Y)|\le d(X,Y)\) for entropic
Ruzsa distance \(d\). A linear uncertainty bound and the inequality
\(L(X)\le C d(X,X)\) are each equivalent to the strong convex
polynomial Freiman--Ruzsa conjecture.
We prove a finite stopping theorem for pairs selected by minimizing
Ruzsa distance with terms for \(L\) and a common parity score.
For each \(\sigma>0\) we choose the coefficients so that, for every
minimizing pair, a sum of \(O_\sigma((1+d(X,Y))^{1+\sigma})\)
independent lifted differences admits a Gaussian comparison in
relative entropy. No initial bound on the largest atom is required.
An exact identity isolates the remaining open inequality along
the walk.
\end{abstract}
\maketitle
{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{A question about Fourier uncertainty}

Let \(A\) be a set of \(n>0\) elements of a finite abelian group
\(G\) of order \(q\). Put \(K=|A+A|/n\). The function
\[
 v_A(x)=\frac{|A\cap(A+x)|}{n}
\]
satisfies \(v_A(0)=1\), \(\sum v_A=n\) and
\(\|v_A\|_2^2\ge n/K\). The last assertion follows by counting
quadruples, since equality of two differences is equality of two
sums after interchanging two entries. Use counting measure, natural
logarithms (except for base two in \(\log_2\)) and the unitary transform
\[
 \widehat f(\chi)=q^{-1/2}\sum_{x\in G}f(x)\overline{\chi(x)}.
\]
Then \(\widehat v_A=\sqrt q\,|\widehat{\ind_A}|^2/n\) is nonnegative
and has sum \(\sqrt q\). For any complex unit vector \(f\) put
\[
 \cU(f)=H(|f|^2)+H(|\widehat f|^2)-\log q,
 \qquad H(p)=-\sum_x p(x)\log p(x).
\]
Since \(H(|f|^2)\le 2\log\|f\|_1\) by Jensen's inequality, we obtain
\begin{equation}\label{intro-chord}
 \cU(v_A/\|v_A\|_2)\le 2\log\frac{n}{\|v_A\|_2^2}
                   \le 2\log K.
\end{equation}
Thus a small sumset supplies a vector with small uncertainty even
when the normalized indicator itself has a large Fourier entropy.
What geometric information about \(A\) can be read from this vector?

\subsection{The covering assertion}
A symmetric convex coset progression in a discrete abelian group is
\[
 P=H+\psi(L\cap C),\qquad P[t]=H+\psi(L\cap tC),
\]
where \(H\) is a finite subgroup, \(L\) a lattice of rank \(r\),
\(C=-C\) a compact convex body in its span and \(\psi:L\to G\)
a homomorphism. The parameter count of \(P[t]\) is
\(|H|\,|L\cap tC|\). We call \(P\) \(t\)-proper if evaluation
\((h,z)\mapsto h+\psi(z)\) is injective on these parameters.

\smallskip
\noindent\textbf{Strong convex polynomial Freiman--Ruzsa \PFR.}
For every finite nonempty \(A\) in any abelian group, put
\(D=\log(2K)\). There is one \(2\)-proper symmetric convex coset
progression of rank \(O(D)\) and doubled parameter count at most \(n\)
whose \(e^{O(D)}\) translates cover \(A\).

\smallskip
All implicit constants in this assertion are absolute. Rank zero
allows a finite subgroup. The quantifiers permit the lattice, the
body and the period subgroup to depend on \(A\).

\subsection{The norm}
Write \(\rho(z)=e^{-\pi\|z\|^2}\) in a Euclidean space.
Determinants are covolumes in the real span, with value one in
dimension zero. A lattice is \emph{weakly stable} if every sublattice
has determinant at least one. Duals are taken in the span.

\begin{definition}\label{test}
Choose a finite subgroup \(H\le G\), a Euclidean lattice \(L\)
of rank \(r\) and a homomorphism \(\phi:L\to G/H\). Require that
\begin{equation}\label{admissible}
            L^*\quad\text{and}\quad\Gamma=\ker\phi
                  \quad\text{are weakly stable}.
\end{equation}
For \(g\in G\) and \(u\in L_{\R}=\spn_{\R}L\) define the test
\begin{equation}\label{atom}
 a_{g,u}(x)=B^{-r}\sqrt{\frac{\det L}{|H|}}\!
       \sum_{\substack{z\in L\\ \phi(z)=x-g+H}}\rho(z-u),
       \qquad B=64.
\end{equation}
On finitely supported functions put
\[
 \cN_G(f)=\sup_{a}\sum_x a(x)|f(x)|,\qquad
 \cG_G(f)=\log\frac{\|f\|_2}{\cN_G(f)}\quad(f\ne0).
\]
The supremum includes all the preceding choices. We drop the group
subscript when it is understood. Write \(a_0=a_{0,0}\) for the
centred test on a given presentation.
\end{definition}

The rank-zero tests are normalized coset indicators. A test of rank
one can already see an arbitrarily long interval. For
\(A=\{0,\ldots,n-1\}\subset\Z\) take \(L=n^{-1}\Z\), \(H=0\),
\(\phi(j/n)=j\). This gives
\(\cN(\ind_A)\ge B^{-1}e^{-\pi}\sqrt n\). For a subgroup coset the
rank-zero test gives \(\sqrt n\), the largest possible value.

\begin{theorem}\label{main}
The functional \(\cN\) is a norm between the counting
\(\ell^\infty\) and \(\ell^2\) norms. For discrete abelian groups,
\[
 \cN_{G_1\times G_2}(f_1\otimes f_2)
       =\cN_{G_1}(f_1)\cN_{G_2}(f_2).
\]
For finite \(G\), if both \(f\) and \(\widehat f\) are nonnegative,
then \(\cN_G(f)=\cN_{\widehat G}(\widehat f)\).
For every unit vector on every finite abelian group,
\begin{equation}\label{almost}
                 \cG(f)\le C\cU(f)\log(2+\cU(f)).
\end{equation}
The assertion \PFR\ is equivalent to the existence of an absolute
constant \(C_0\) such that, on the same class of unit vectors,
\begin{equation}\label{linear}
                        \cG(f)\le C_0\cU(f).
\end{equation}
\end{theorem}

The linear estimate is open. The passage from sets to arbitrary
complex functions uses a signed sum of Fourier matrix elements on
pairs of probability levels. We show that one pair of levels has
large correlation with an error depending only on the uncertainty.
The logarithm in \eqref{almost} enters when covering a set extracted
from those levels. Raghavan \cite[Theorem 1.4]{Raghavan} obtains
the logarithmic covering cost \(O(D\log(2+D))\) for sets.
Our unconditional estimate retains that order of loss. We use
the exterior estimate in \cite[Section 6]{Walk} to keep the rank
of a witnessing test at \(O(1+\cU(f))\). The passage back to sets
uses the following comparison, with no small-doubling assumption.

\begin{theorem}\label{cubic}
For every nonempty finite set in a finite abelian group put
\[
 X_A=\frac{\cN(\ind_A)}{\sqrt n},\qquad
 Y_A=\frac{\cN(v_A)}{\sqrt n}.
\]
Then \(X_A^3\le Y_A\le X_A\). The lower exponent three is optimal
even up to absolute multiplicative constants.
\end{theorem}

Manners \cite[Theorem 1.4 and Remark 1.6]{Manners} proved the
equivalence of the convex and ellipsoid formulations over the
integers and described the use of correlation with folded
Gaussians. The collision formulation in \cite[Section 8]{Collision}
prescribes the collision probability of the physical image exactly.
The issue for a product norm is that a joint test may identify
parameters across the factors. In Section~\ref{sec:split} we split
the first evaluation kernel at a sublattice of minimum determinant.
A finite index produced by the split occurs again in the order of
a subgroup. Their cancellation gives the product identity with
constant one. This matters for \eqref{linear}, since tensor powers
then remove an additive constant in the logarithmic loss.

Section~\ref{sec:extreme} reduces \eqref{linear} to a bound on
extreme nonnegative Fourier fixed vectors. Section~\ref{sec:time}
gives a second equivalence. After discarding all but a polynomial
fraction of the set, one asks for a bound on the reciprocal peak
of every Gaussian obtained from two laws on the retained set by
whitening their mixed difference presentation. No rank bound is
imposed on this family.

\subsection{Gaussian test entropy}

Let \(K_G\) be the closed convex hull of the tests in
Definition~\ref{test}. For a law \(p\) on a finite abelian group set
\[
 L(p)=\min_{a\in K_G}\E_{x\sim p}\log\frac1{a(x)}-\tfrac12H(p).
\]
The minimum is the classical convex corner entropy
\cite[Section 6]{BTW} for the downward closure of \(K_G\).
The quotient inequality for the Gaussian norm gives a concrete
interpretation of \(L(p)\). On words with letter frequencies
converging to \(p\), the norm loss of the type class per letter
converges to \(L(p)\) (Proposition~\ref{type}).
Write \(d(X,Y)=H(X'-Y')-(H(X)+H(Y))/2\), using independent
copies. The results of Section~\ref{sec:law} give
\[
 L(X,Y)=L(X)+L(Y)\ \text{for independent inputs},\qquad
 |L(X)-L(Y)|\le d(X,Y).
\]
We prove \(L(X)\ll d(X,X)\log(2+d(X,X))\). Removing the logarithm
is equivalent to \PFR. Although \(\cG(\sqrt p)\le L(p)\), even
a two-point law can give strict inequality.

\subsection{Finite stopping without an atom bound}

If the linear bound fails, how long can a pair with large
Gaussian cost retain that cost under addition? On a finite
abelian group \(G\) minimize
\[
 d(X,Y)-\epsilon\big(L(X)+L(Y)\big)-\lambda P(X,Y)
\]
over pairs of laws. To define the parity score \(P\), lift the
two supports to an abelian group \(H=T_0\oplus\Lambda\) with
one anchor per support and all equalities of mixed differences
as relations. Evaluation \(\psi:H\to G\) recovers the inputs
up to translation. The score tests how much entropy the two
lifted inputs retain in each common binary quotient of the free
lattice \(\Lambda\) (Section~\ref{sec:parity}). At a minimum
\(P(X,Y)=r=\rk\Lambda\). For fixed small \(\lambda>0\),
\PFR\ is equivalent to the minimum being zero on every finite
abelian group for some \(\epsilon>0\).

Let \(W_k\) be the sum of \(k\) independent copies of the lifted
difference. The mixed relations give \(H(W_1)=H(X'-Y')\).
At later times distinct totals can have the same image in \(G\).
We measure entropy growth in \(H\) and evaluate \(L\) in \(G\).

\smallskip
\noindent\textbf{Finite stopping (Theorem~\ref{stopping}).}
\emph{Fix a sufficiently small absolute \(\lambda>0\).
For each \(\sigma>0\) and all sufficiently small \(\epsilon>0\),
every minimizing pair satisfies}
\[
 \lambda r+2\epsilon L(\psi W_k)
 \le \tfrac12\big(H(W_{2k})-H(W_k)\big)
 \qquad\big(k\ge C_\sigma(1+d(X,Y))^{1+\sigma}\big).
\]
\emph{At each such time, \(W_k\) has relative entropy \(O(1+r)\)
with respect to a translate of a lattice Gaussian on \(\Lambda\)
times uniform measure on \(T_0\).}

\smallskip
The time bound is uniform in the group order and the individual
input entropies at fixed distance. The proof
conditions just one operand of the walk. This controls the
Fourier integral outside the range of Theorem~\ref{lift} while
increasing the entropy upper bound by at most one entropy increment.
Returning to the initial pair requires a bound on the cumulative
saving from changing tests on conditional laws. The exact
identity in Theorem~\ref{account} isolates this open estimate
in \eqref{remaining}.

For selection on a prescribed set, Theorems~\ref{preliminary}
and~\ref{set-time} give a preliminary restriction and a comparison
at time \(O(D\log(2+D))\), respectively, with different penalties.

\section{Determinants and Gaussian sums}\label{sec:lattices}

For a lattice \(L\) and \(s>0\) put
\[
 \rho_s(L-u)=\sum_{z\in L}e^{-\pi\|z-u\|^2/s^2},\qquad
 \rho(L-u)=\rho_1(L-u),\qquad \delta(L)=\min_{M\le L}\det M .
\]
The zero sublattice participates in the minimum. At each positive
rank the exterior lattice is discrete, so a minimum exists.
A minimizer is primitive, since passing to the saturation divides
its determinant by the index.

\begin{lemma}\label{det}
Let \(M=L\cap V\) minimize the determinant, where \(V=\spn_{\R}M\).
Then \(M^*\) and \(\pi_{V^\perp}L\) are weakly stable, with \(\pi\)
denoting orthogonal projection. For every lattice \(\Gamma\le L\)
there is a minimizer of \(\delta(\Gamma)\) contained in \(V\).
\end{lemma}
\begin{proof}
For a subspace \(V\) spanned by lattice vectors, extend a basis
of \(L\cap V\) to a basis of \(L\). The projected additional vectors
form a basis of the projection. Thus
\[
 \det L=\det(L\cap V)\det(\pi_{V^\perp}L),\qquad
 (\pi_{V^\perp}L)^*=L^*\cap V^\perp .
\]
Lifting any sublattice of the projection together with \(M\)
proves the first assertion for the projection. For a primitive
sublattice \(D\le M^*\), with span \(E\), the projection of \(M\)
to \(E\) is \(D^*\). Hence
\(\det D=\det(M\cap E^\perp)/\det M\ge1\). Nonprimitive
sublattices have larger determinants than their saturations.

For \(R\le\Gamma\) one has
\begin{equation}\label{contraction}
 \det R\ge\det(R\cap V)\det(\pi_{V^\perp}R)
          \ge\det(R\cap V).
\end{equation}
Indeed, first project off the span of \(R\cap V\), where the
determinant factors exactly. Further projection contracts the
exterior product of the remaining basis vectors. Their images
are independent since they form a basis of a subgroup of the
discrete projection of \(L\). The second inequality follows from
weak stability. Intersect a minimizer for \(\Gamma\) with \(V\).
\end{proof}

Weak stability passes to sublattices. It also passes to orthogonal
direct sums by the first inequality of \eqref{contraction} with one
summand as \(V\). The dual identity in the proof shows that weak
stability of the dual persists under orthogonal projection off a
lattice subspace.

For \(r=\rk L\), Poisson summation gives
\[
 \rho_s(L)=\frac{s^r}{\det L}\rho_{1/s}(L^*),\qquad
 \rho_s(L-u)\le\rho_s(L),\qquad
 \rho_s(L)\le s^r\rho(L)\quad(s\ge1).
\]
For the middle bound project \(u\) into the span and use positivity
of the Fourier coefficients there. We use the all-scale heat trace
bound in the final proof of \cite[Section 4, Theorem 1.7]{LRR}.
For weakly stable \(L\) it gives at \(s=1\)
\[
 \rho(L)\le c^r,\qquad c=(1-e^{-1/(2e)})^{-1}<6 .
\]
This also holds in dimension one by comparison with the sum on
\(\Z\) and in dimension zero by convention. In general
\begin{equation}\label{theta}
                \delta(L)^{-1}\le \rho(L)\le c^r/\delta(L).
\end{equation}
Indeed a minimum determinant sublattice \(M\) has mass at least
\(1/\det M\) by Poisson summation. Sum first on its cosets and
bound each shifted mass by \(\rho(M)=\rho(M^*)/\det M\).
Lemma~\ref{det} bounds the two remaining Gaussian sums.

Write \(V_a=|H|/\det L\) for the parameter of the test
\eqref{atom} and put \(\omega=c/B<1\). The mass of a test is
estimated on \(L\), and the mass at a single point on a translate
of \(\Gamma\). Hence
\begin{equation}\label{bounds}
 \|a\|_1\le\omega^r\sqrt{V_a},\qquad
 \|a\|_\infty\le a_0(0)\le\omega^r/\sqrt{V_a},
 \qquad \|a\|_2\le\omega^r .
\end{equation}
These inequalities give the upper norm bound. Singletons give
the lower bound, and nonnegativity of each test gives the triangle
inequality. Translating \(f\) does not change \(\cN(f)\).

\section{Splitting a test over a quotient}\label{sec:split}

\begin{theorem}\label{fubini}
Suppose \(\pi:G\to Q\) is a surjection of discrete abelian groups
with kernel \(K_0\). For \(x\in Q\) choose any lift \(s(x)\) and
put \(f_x(y)=f(s(x)+y)\) for \(y\in K_0\). Then
\[
          \cN_G(f)\le\cN_Q\big(x\mapsto\cN_{K_0}(f_x)\big).
\]
There is no splitting hypothesis on the group extension.
\end{theorem}
\begin{proof}
Fix a test with data as in Definition~\ref{test}. Put
\(J=\pi H\), \(H_2=H\cap K_0\), and let
\(\phi_1:L\to Q/J\) be the composition of \(\phi\) with the
induced map. Minimize determinant in \(\ker\phi_1\), obtaining
\(M_2\) with real span \(W\). Put
\[
 S=L\cap W,\quad P=\pi_{W^\perp},\quad L_1=PL,\quad
 H_1/J=\phi_1(S)\le Q/J .
\]
Here \(H_1\) is the full inverse image in \(Q\).
Since \(S\cap\ker\phi_1=M_2\), the subgroup and determinant
identities are
\[
 |H_1||H_2|=|H|[S:M_2],\qquad
 \det L=\det L_1\det S,\qquad \det M_2=[S:M_2]\det S .
\]
In particular
\begin{equation}\label{cancel}
 \boxed{\quad\frac{\det L_1}{|H_1|}\frac{\det M_2}{|H_2|}
                         =\frac{\det L}{|H|}\quad}
 \qquad \rk L_1+\rk M_2=r .
\end{equation}

The map on \(L_1\) induced by \(\phi_1\) takes values in \(Q/H_1\)
and has kernel \(P(\ker\phi_1)\). This kernel and \(M_2^*\) are
weakly stable by Lemma~\ref{det}. Also \(L_1^*\le L^*\).
For \(m\in M_2\) take any representative of \(\phi(m)\) in
\(K_0\). One exists since its projection lies in \(J\). Its class
modulo \(H_2\) defines a homomorphism with kernel
\(M_2\cap\Gamma\), again weakly stable. These are the two
admissible presentations.

For a fixed \(\ell\in L_1\), the possible values of \(\pi x'\)
as \(x'\) ranges over \(g+\phi(z)\), \(Pz=\ell\), form exactly
one coset of \(H_1\). Fix such a value \(x\) and a contributing
\(z_0\). All parameters over \((\ell,x)\) form \(z_0+M_2\).
After subtracting \(s(x)\) the physical points for each such
parameter are a coset of \(H_2\), with a common translation
followed by the homomorphism just constructed on \(M_2\).
Orthogonality gives
\[
 \rho(z_0+m-u)=\rho(\ell-Pu)\rho(m-\pi_W(u-z_0)).
\]
By \eqref{cancel} the prefactor in \eqref{atom} splits exactly.
Sum over \(m\) and the \(H_2\) coset to obtain at most
\(\cN_{K_0}(f_x)\) after including the second prefactor. The
remaining sum is one admissible test on \(Q\), with shift \(\pi g\)
and centre \(Pu\). This proves the inequality.
\end{proof}

\begin{cor}\label{multiplicative}
The norm is unchanged on extending a function on a subgroup by zero.
It is multiplicative on tensor products.
\end{cor}
\begin{proof}
For extension by zero apply Theorem~\ref{fubini} with that subgroup
as kernel and use the norm of a singleton in the quotient. Conversely
a test on the subgroup is also a test in the larger group.
For a tensor product apply the theorem to the first coordinate.
In the reverse direction take the orthogonal sum of the two lattices
and the products of the subgroups, maps and centres. The dual and
kernel conditions hold by closure under orthogonal sums.
\end{proof}

For example, consider \(G=\Z\), \(\pi:\Z\to\Z/m\Z\),
\(L=m^{-1}\Z\), \(H=0\), \(\phi(j/m)=j\). One may take
\(M_2=\Z\), so \(S=L\), \([S:M_2]=m\) and \(H_1=Q\).
Thus the index in \eqref{cancel} can be arbitrarily large already
in rank one.

If one joint test on \(f^{\otimes k}\) has value at least
\(e^{-kb}\) for a unit vector \(f\), a single test on \(f\) has
value at least \(e^{-b}/2\) and rank at most
\((b+\log 2)/\log(1/\omega)\), by \eqref{bounds}.
This conclusion allows a lattice mixing all \(k\) copies.

\section{Fourier duality and the cost of taking differences}\label{sec:fourier}

\begin{prop}\label{dual}
For a test on a finite abelian group, the Fourier transform of its
centred version is a centred test on the dual group and
\[
                    |\widehat a_{g,u}|\le\widehat a_0 .
\]
Consequently \(\cN_G(f)\le\cN_{\widehat G}(\widehat f)\) for
\(f\ge0\). If also \(\widehat f\ge0\), equality holds and one
can restrict the supremum to centred tests.
\end{prop}
\begin{proof}
Let \(J\) be the inverse image of \(\phi(L)\) in \(G\). Now
\(\Gamma\) has finite index in \(L\). The dual presentation is
\[
           \Gamma^*\longrightarrow\widehat G/J^\perp,
           \qquad \text{kernel } L^* .
\]
Indeed \(v\in\Gamma^*\) gives the character
\(z\mapsto e^{2\pi i\langle v,z\rangle}\) on \(L/\Gamma\simeq J/H\).
Extend it from \(J\) to \(G\). Two extensions differ by a character
in \(J^\perp\), so the map is well defined and additive. An extension
exists by adjoining generators successively and taking roots in
the circle. The two conditions in \eqref{admissible} interchange.

The transform vanishes off \(H^\perp\). For \(\chi\in H^\perp\),
represent \(\chi\phi\) by \(v\) modulo \(L^*\). Poisson summation
gives
\[
 \widehat a_{g,u}(\chi)=
 \frac{B^{-r}\sqrt{|H|}}{\sqrt{q\det L}}\,\overline{\chi(g)}
  \sum_{\xi\in v+L^*}\rho(\xi)e^{-2\pi i\langle \xi,u\rangle}.
\]
Since \(\det\Gamma=\det L\,|J|/|H|\) and
\(|J^\perp|=q/|J|\), the scalar preceding the phase equals
\(B^{-r}\sqrt{\det\Gamma^*/|J^\perp|}\). At zero shifts this
is exactly the dual test. Parseval and the triangle inequality
prove the inequality for \(f\ge0\). When both functions are
nonnegative, the same computation bounds the shifted pairing by
the centred pairing. Apply the inequality again on the dual and
use invariance under reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cubic}]
Since \(v_A\) is the mean of the translates \(\ind_{A-y}\) for
\(y\in A\), convexity gives \(Y_A\le X_A\).
For a single test put \(x_a=\langle\ind_A,a\rangle/\sqrt n\)
and \(y_a=\langle v_A,a_0\rangle/\sqrt n\), using the counting
inner product. By Proposition~\ref{dual} and Cauchy--Schwarz,
\begin{align*}
 \langle\ind_A,a\rangle^2
 &\le\left(\sum_\chi |\widehat{\ind_A}(\chi)|\widehat a_0(\chi)\right)^2\\
 &\le\left(\sum_\chi\widehat a_0(\chi)\right)
           \left(\sum_\chi|\widehat{\ind_A}(\chi)|^2
                                          \widehat a_0(\chi)\right)\\
 &= a_0(0)\,n\langle v_A,a_0\rangle .
\end{align*}
Thus \(x_a^2\le\sqrt n\,a_0(0)y_a\). The other estimate uses only
the total mass of the test. By \eqref{bounds},
\[
 x_a\sqrt n\,a_0(0)\le\|a\|_1 a_0(0)\le\omega^{2r}.
\]
Multiplying gives \(x_a^3\le\omega^{2r}y_a\). Take the supremum.

For sharpness let \(H\) be cyclic of order \(m\), let
\(G=H\times\F_3^k\), and take
\[
 A=(H\times\{0\})\cup\{(0,e_i):1\le i\le k\},
 \qquad n=m+k,\quad \alpha=m/n .
\]
The coset test gives \(X_A\ge\sqrt\alpha\). In
\(n v_A=m\ind_{H\times\{0\}}+R\), the two kinds of cross
differences give \(2mk\) distinct sites of weight one. Differences
of distinct extra vertices give another \(k(k-1)\) such sites,
and \(R(0)=k\). Hence \(\|R\|_2^2\le2kn\) and
\[
             Y_A\le\alpha^{3/2}+\frac{\sqrt{2k}}{n}.
\]
Take \(m=t^4\), \(n=t^5\) for integers \(t\to\infty\).
It follows that \(X_A\to0\) and \(Y_A/X_A^3\to1\).
\end{proof}

\begin{cor}\label{chordloss}
For a finite nonempty subset of a finite abelian group,
\[
 \cG(\ind_A)\le\cG(v_A)+\tfrac12\log K,\qquad
 \cG(v_A)\le3\cG(\ind_A).
\]
\end{cor}
\begin{proof}
Use \(\sqrt{n/K}\le\|v_A\|_2\le\sqrt n\) in
Theorem~\ref{cubic}.
\end{proof}

\subsection{Estimating the autocorrelation norm from a sample}

Write \(\mu=U_A\) and
\(\nu^\circ(\chi)=\sum_x\nu(x)\overline{\chi(x)}\) for the
probability transform. To estimate \(Y_A\), we can discard tests
whose peak is large and use one sample for all remaining tests.

\begin{prop}\label{sample}
For \(R\ge1\) and a probability \(\nu\) on \(A\), put
\[
 Z_R(\nu)=\sup_{\substack{a\ {\rm centred\ test}\\\sqrt n\,a(0)\le R}}
       \sqrt n\sum_{x,y}\nu(x)\nu(y)a(x-y).
\]
If \(\|\nu^\circ-\mu^\circ\|_\infty\le\eps\), then
\[
               |Z_R(\nu)-Y_A|\le\max(1/R,2\eps R).
\]
For \(0<\eps\le1/2\), a rational law on \(O(K\log(2n)/\eps^2)\)
sites therefore suffices for error \(\sqrt{2\eps}\).
\end{prop}
\begin{proof}
For \(\mu\) the unrestricted supremum is \(Y_A\) by
Proposition~\ref{dual}. Each excluded test contributes at most
\(\|a\|_1/\sqrt n\le1/(\sqrt n\,a(0))<1/R\) by \eqref{bounds}.
For a retained test the character expansion has nonnegative
coefficients summing to \(a(0)\). Replacing \(\mu\) by \(\nu\)
changes each squared Fourier modulus by at most \(2\eps\),
so the score changes by at most \(2\eps R\). This proves the
bound. Take \(R=(2\eps)^{-1/2}\).

For completeness we give the empirical argument of
\cite[Section 10]{Polar}. Let \(\nu\) be the empirical law of
\(m\) independent uniform draws from \(A\), and set
\(P=\nu^\circ-\mu^\circ\). For any integer \(j\ge1\), \(P^j\)
has at most \(|jA|\) frequencies. Cauchy--Schwarz gives
\[
 \E\|P\|_\infty^{2j}\le |jA|\int_{\widehat G}\E|P|^{2j}
                  \le n K^j(Cj/m)^j
\]
with probability Haar measure. Indeed \(|jA|\le nK^j\) by
iterating Lemma~\ref{growth} below with \(Z_0=A\). At each
character the real and imaginary parts are centred averages
of bounded variables, so integrating the tail bound
\(4e^{-mt^2/4}\) gives the moment estimate.
Take \(j=\lceil\log(2n)\rceil\) and
\(m=\lceil C'Kj/\eps^2\rceil\) for sufficiently large \(C'\).
The expectation is then less than \(\eps^{2j}\).
\end{proof}

The same support bound allows exact matching of the first two
moments of rational Freiman coordinates and simultaneous
approximation of every Freiman phase \cite[Theorem 1.3]{Sample}.

\section{Gaussian tests and convex progressions}\label{sec:cover}

In comparing tests with probability measures one has to account for
every preimage of a physical point. The next lemma permits an
arbitrary lattice and evaluation kernel at the outset.

\begin{lemma}\label{normalize}
Let \(p\) be the image of the law \(\rho(z)/\rho(L)\) on \(L\)
under \(\phi:L\to G/H\), made uniform in each coset of the finite
subgroup \(H\), and then translated. Suppose \(b\ge1\) and
\[
 \rk L\le b,\qquad \|p\|_2^2\le e^b/n,\qquad p(A)\ge e^{-b}.
\]
Then \(\cN(\ind_A)\ge e^{-O(b)}\sqrt n\). The test giving this
bound can be taken of rank at most \(\rk L\).
\end{lemma}
\begin{proof}
Put \(r=\rk L\), \(\Gamma=\ker\phi\). The peak is
\(P=\rho(\Gamma)/(|H|\rho(L))\) by shifted maximality. At a point
with representative \(z\) relative to the translate, the value is
at least \(P\rho(z)\), by pairing \(\gamma,-\gamma\) in the sum
on \(z+\Gamma\). Average at a random point of law \(p\) to get
\[
 e^{-b}/n\le P,\qquad
 \|p\|_2^2\ge P\,\rho(\sqrt2 L)/\rho(L)\ge 2^{-r/2}P.
\]
The last comparison follows from Poisson summation. By
\eqref{theta} the number
\[
                  V=|H|\delta(\Gamma)/\delta(L)
\]
lies between \(ne^{-O(b)}\) and \(ne^{O(b)}\).

Choose \(L_E=L\cap E\) minimizing determinant in \(L\).
Lemma~\ref{det} gives a minimizer \(\Gamma_W=\Gamma\cap W\)
in \(\Gamma\) with \(W\subseteq E\). Each subspace is the span
of its indicated minimizer. Before multiplication by the prefactor
in \eqref{atom} the sum on \(A\) is at least
\(e^{-b}|H|\rho(L)\). Group this sum by \(\pi_{E^\perp}z\).
The Gaussian weights on that projection sum to at most \(c^r\).
There is therefore one slice whose sum, after removing the projected
weight, is at least \(e^{-O(b)}|H|/\delta(L)\).
Subtract a representative of that slice from the parameters and
adjust the physical translation. Its remaining weights are a
Gaussian on \(L_E\) with a possibly nonzero real centre.

Set \(S=L\cap W\), enlarge \(H\) to \(H'\) with
\(H'/H=\phi(S)\), and let \(L'=\pi_{W^\perp}L_E\). The spanning
property of \(\Gamma_W\) makes the index below finite, and
\[
 \frac{|H'|}{\det L'}=
 \frac{|H|[S:\Gamma_W]\det S}{\delta(L)}
 =V .
\]
The dual of \(L'\) is weakly stable. The induced map to \(G/H'\)
has kernel \(\pi_{W^\perp}(\Gamma\cap E)\), contained in the weakly
stable lattice \(\pi_{W^\perp}\Gamma\). At each projected parameter,
fix a physical point in its \(H'\)-coset. The original parameters
in the slice representing that point form one translate of
\(\Gamma_W\). Hence the sum of their omitted \(W\)-weights is at
most \(\rho(\Gamma_W)\le c^r/\delta(\Gamma)\).
Keeping just the projected Gaussian with the projected centre
therefore gives an unnormalized sum at least \(e^{-O(b)}V\).
The new prefactor is \(B^{-\rk L'}/\sqrt V\), as required.
\end{proof}

\subsection{Testing a Gaussian on the differences of a set}

For a centred Gaussian image \(p\) as in Lemma~\ref{normalize}, put
\[
 Q_A(p)=\langle v_A,p\rangle=\frac1n\sum_{x,y\in A}p(x-y),
 \qquad S_A(p)=\frac{Q_A(p)}{\sqrt{np(0)}}.
\]
The numerator is the mean mass of \(A-y\) for \(y\) uniform on
\(A\). Dividing by the square root of the peak also penalizes
concentration on too few differences.

\begin{cor}\label{unified}
For finite \(G\),
\[
 1+\cG(\ind_A)\asymp
 1+\inf_{p}\left(r+\log\frac1{S_A(p)}\right),
\]
where the infimum runs over centred Gaussian presentations of
arbitrary rank \(r\), including uniform noise on a subgroup.
\end{cor}
\begin{proof}
Since \(Q_A(p)\le\min(1,np(0))\), we have
\(S_A(p)\le\min(\sqrt{np(0)},1/\sqrt{np(0)})\).
Thus \(S_A(p)\ge e^{-b}\) implies \(np(0)\le e^{2b}\)
and \(Q_A(p)\ge e^{-2b}\). Some translate has mass at least
\(e^{-2b}\) on \(A\). Apply Lemma~\ref{normalize} using
\(\|p\|_2^2\le p(0)\) and budget \(1+r+2b\).

Conversely, Proposition~\ref{dual} and Theorem~\ref{cubic}
give a centred test \(a\) whose value on \(v_A\) is at least
\(\sqrt n X_A^3/2\). For \(p=a/\|a\|_1\), \eqref{bounds} gives
\[
 \frac{X_A^3}{2}\le\frac{\langle v_A,a\rangle}{\sqrt n}
 =\sqrt{\|a\|_1a(0)}\,S_A(p)\le\omega^r S_A(p).
\]
Take logarithms and use \(\omega<1\).
\end{proof}

\subsection{Capturing a subset in a progression}

\begin{prop}\label{capture}
For \(b\ge1\) and nonempty finite \(A\) the following implications
hold with absolute constants.
\begin{enumerate}
\item If \(\cN(\ind_A)\ge e^{-b}\sqrt n\), a translate of a
\(2\)-proper symmetric convex coset progression of rank \(O(b)\)
and doubled count at most \(n\) contains at least \(ne^{-O(b)}\)
members of \(A\).
\item If a translate of a symmetric convex coset progression of
rank \(r\le b\) and count at most \(ne^b\) contains at least
\(ne^{-b}\) members of \(A\), then
\(\cN(\ind_A)\ge e^{-O(b)}\sqrt n\), witnessed in rank at most \(r\).
\end{enumerate}
\end{prop}
\begin{proof}
For the first part take a test of value at least \(e^{-b}\sqrt n/2\).
By \eqref{bounds}, \(r=O(b)\) and \(|\log(V_a/n)|=O(b)\).
The contribution of \(\|z-u\|>R\) is bounded by
\[
       e^{-\pi R^2/2}\,2^{r/2}\omega^r\sqrt{V_a}
\]
by changing the Gaussian width to \(\sqrt2\). Choose \(R^2\)
a sufficiently large absolute multiple of \(b\). At least half the
value remains. By the pointwise estimate in \eqref{bounds} this
requires \(ne^{-O(b)}\) distinct points of \(A\). Subtracting one
occupied parameter puts the others in the ball of radius \(2R\).
The count including the period is at most
\(|H|e^{4\pi R^2}\rho(L)\le ne^{O(b)}\).
Lift \(\phi\) on a lattice basis to obtain a homomorphism to \(G\).
The adjustment in Lemma~\ref{adjust} below gives the claim.

For the other direction use the two-sided lattice-site covering
in the proof of \cite[Theorem 1.4]{Manners}. In lattice coordinates
there is a centred ellipsoid \(E\) such that \(C\cap L\) is covered
by \(e^{O(r)}\) lattice translates of \(E\cap L\), and conversely.
These statements also hold in rank zero with \(E=\{0\}\).
One translate of the corresponding ellipsoid progression contains
\(ne^{-O(b)}\) distinct contacts. For \(r>0\) use coordinates
making \(E\) the ball of radius \(\sqrt r\). Let \(p\) be the
translated Gaussian image with subgroup noise in these coordinates.
Its mass in the translated progression is at least one half.
Indeed the mean squared length upstairs is at most \(r/(2\pi)\)
by differentiation of Poisson summation in the width parameter.
For rank zero this mass is one.

Since \(|H|\,|E\cap L|\le ne^{O(b)}\), the peak of \(p\) is at
least \(e^{-O(b)}/n\). Every contact has probability at least
\(e^{-\pi r}\) times the peak by the opposite-pair estimate in
Lemma~\ref{normalize}. Summing over the distinct contacts bounds
the peak above by \(e^{O(b)}/n\) and gives \(p(A)\ge e^{-O(b)}\).
Use \(\|p\|_2^2\le\|p\|_\infty\) and Lemma~\ref{normalize}.
This argument permits collisions among the original parameters.
\end{proof}

\begin{lemma}\label{adjust}
Suppose a translate of \(H+\psi(L\cap C)\) contains at least
\(ne^{-b}\) distinct points of \(A\), its rank is at most \(b\)
and its parameter count at most \(ne^b\), with \(b\ge1\).
The conclusion of Proposition~\ref{capture}(1) holds.
\end{lemma}
\begin{proof}
We give the adjustment from \cite[Section 6]{Collision} in the
present notation. Write \(r=\rk L\). Packing disjoint open
translates of \(vC/2\) centred on \(uC\cap L\) shows that the
latter sites are covered by at most \((1+2u/v)^r\) lattice
translates of \(vC\cap L\) for \(u,v>0\).

Put \(N=\ker(L\to G/H)\), \(m=|N\cap C|\),
\(M=|N\cap16C|\), so \(M\le33^r m\). Set \(\eta=1/(16M)\).
Choose a real linear functional \(\ell\) for which
\(\|\ell(z)\|_{\R/\Z}>4\eta\) on the nonzero sites of \(N\cap16C\).
Indeed independent uniform values modulo one on a lattice basis
give failure probability \(8\eta\) per site. For each contact \(x\)
choose a representative \(z_x\in C\) after removing the translate.
The \(m\) representatives in \(z_x+(N\cap C)\) lie in \(2C\) and
have separated phases. An interval of length \(\eta\) with random
origin catches at least one of them with probability \(m\eta\).
Fix an interval catching at least this fraction of the contacts.

Take differences from one caught contact. Lifting the phases to the
same real interval shows that the differences lie in the image of
\[
      \{(z,j): z\in4C,\ |\ell(z)-j|\le\eta\}
              \quad\text{on }L\times\Z,\qquad (z,j)\mapsto\psi(z),
\]
with period \(H\). On the double, a collision modulo \(H\) forces
the parameter difference in \(L\) to belong to \(N\cap16C\) and
have phase norm at most \(4\eta\). It must vanish, and the integer
difference then vanishes too. The count at scale one is at most
\(9^r|H|\,|C\cap L|\) by packing and injectivity. We have obtained
a \(2\)-proper progression of rank \(O(b)\) with count \(ne^{O(b)}\)
or less and at least \(ne^{-O(b)}\) contacts after translation.

Reuse \(L,C,r\) for this progression and put \(h=|H|\).
If \(h\le n\), intersect \(C\) with growing centred ellipsoids
whose quadratic form separates its sites up to sign. The number of
sites starts at one and increases by pairs. Choose an intersection
\(D_0\) with at most \(n/h\) sites and at least one third of
\(\min(n/h,|C\cap L|)\), keeping \(C\) if already small enough.
A maximal family of disjoint translates of \((D_0/4)\cap L\)
centred at sites of \(C\) has at most
\[
 \frac{|2C\cap L|}{|(D_0/4)\cap L|}
 \le 5^r9^r\frac{|C\cap L|}{|D_0\cap L|}=e^{O(b)}
\]
members. Their centres plus \((D_0/2)\cap L\) cover \(C\cap L\).
The new body \(D_0/2\) meets the doubled count requirement.

If \(h>n\), choose consecutive terms \(J<J'\) of a composition
series of \(H\) with \(|J|\le n<|J'|\). In the prime order
quotient \(J'/J\) take a generator and the centred interval
of radius \(\lfloor(n/|J|-1)/4\rfloor\). Its double is proper
and has at most \(n/|J|\) sites. The interval has at least
\(n/(5|J|)\) sites. Lift the generator, include period \(J\),
and omit the axis at radius zero. Consecutive intervals cover
\(H\) in \(O(h/n)\) translates of this progression. There are at
most \(ne^{O(b)}/h\) outer parameters. In either case one of the
new translates keeps at least \(ne^{-O(b)}\) contacts.
\end{proof}

Given such contacts \(T\subseteq A\) in a translate of \(P\),
maximal disjoint translates of \(T\) by members of \(A\) number
at most \(Kn/|T|\). Their centres plus \(T-T\) cover \(A\).
As \(T-T\subseteq P[2]\), at most a further \(5^{\rk P}\)
translates of \(P\) suffice. In particular \PFR\ is equivalent to
\begin{equation}\label{setgoal}
                        \cG(\ind_A)=O(\log(2K)).
\end{equation}

For example, suppose \(A\) lies in the image of a product of
at most \(Mn\) points under an injective map preserving pair sums,
and each factor has doubling at most \(\kappa\). The cover in
\cite[Theorem 1.1]{Collision} and Proposition~\ref{capture}(2)
applied to its most populated translate give
\(\cG(\ind_A)=O_\kappa(\log(2KM))\), independently of the
number of factors.

\begin{lemma}\label{finite}
It suffices to prove \PFR\ in finite abelian groups.
\end{lemma}
\begin{proof}
We include the compactness argument. An explicit uniform modulus
for an analogous fixed budget is given in \cite[Section 8]{Sample}.
Work in the group generated by \(A\), a product of a finite group
and \(\Z^d\), and reduce the free coordinates modulo \(m!\).
All pair-sum comparisons survive unchanged for large \(m\).
The hypothesized covers have uniformly bounded rank, parameter
count and number of translates for this fixed set.

There are only finitely many parameter patterns to consider.
Restrict the lattice to the span of the sites. In positive rank
\(s\), use \(s\) independent sites of maximal absolute determinant
as a frame. Every site is in \([-1,1]^s\) in this frame by
Cramer's rule. The lattice contains \(\Z^s\) with index at most
\((2s)^s n\). Indeed representatives modulo the frame lattice in
its half-open parallelotope lie in \(sC\). In each residue class
modulo \(2s\) times the full lattice, subtract a fixed member and
divide by \(2s\) to inject into \(C\cap L\). A bounded index gives
only finitely many superlattices of \(\Z^s\), by clearing the
index. Replace the body by the convex hull of its sites. The
rank-zero case is immediate.

Along a subsequence fix this pattern, the abstract finite subgroup
and one membership representation per point. The memberships and
the relations on generators of the subgroup give a fixed integer
linear system in the translation centres, lattice generator images
and period generators. Smith normal form on each free coordinate
shows that solvability modulo arbitrarily large factorials implies
integral solvability, including the zero rows. The finite coordinates
already solve their system. The resulting image may have a smaller
period and additional collisions, but still covers \(A\) within the
upper count. Apply Lemma~\ref{adjust} to a most populated translate
and use the preceding packing argument.
\end{proof}

\section{Two probability levels in a unitary transform}\label{sec:levels}

For the next result \(U\) can be any \(q\)-by-\(q\) unitary matrix
with entries of modulus \(q^{-1/2}\). Write \(g=Uf\),
\(\|f\|_2=1\), \(P=|f|^2\), \(Q=|g|^2\), and
\(u=H(P)+H(Q)-\log q\). In particular \(u\ge0\). Indeed, interpolate
the \(\ell^1\)-to-\(\ell^\infty\) and \(\ell^2\)-to-\(\ell^2\)
bounds to get
\(\|Uf\|_{p/(p-1)}\le q^{1/2-1/p}\|f\|_p\) for \(1<p\le2\).
Differentiate the logarithms from the left at equality at \(p=2\),
using \((d/dp)\log\|f\|_p|_{p=2}=-H(P)/4\).

On positive entries define the integer levels
\[
 I(x)=\lfloor-\log P(x)\rfloor,\qquad
 J(y)=\lfloor\log(qQ(y))\rfloor .
\]
Let \(f_i,g_j\) denote restrictions to the respective levels,
extended by zero. Put \(p_i=\|f_i\|_2^2,\ q_j=\|g_j\|_2^2\)
and \(c_{ij}=\langle Uf_i,g_j\rangle\), linear in the first entry.
The row and column sums of this complex matrix are \(p_i,q_j\).

\begin{theorem}\label{rectangle}
With \(L=\lceil4(u+16)\rceil\), two occupied levels satisfy
\[
 |i-j|<L,\qquad
 |c_{ij}|\ge\frac{\sqrt{p_iq_j}}{2(2L+1)},\qquad
 \sqrt{p_iq_j}\ge\frac{e^{-(L+1)/2}}{2(2L+1)} .
\]
\end{theorem}
\begin{proof}
The row and column sums give
\(\sum_{ij}(i-j)\Re c_{ij}\le u+1\).
We need a bound involving \(|i-j|\), even though the coefficients
may have either sign. Since \(qP(x)Q(y)\ge e^{j-i-1}\) on a pair
of levels, summing absolute values there gives
\begin{equation}\label{entry}
                      |c_{ij}|\le e^{(i-j+1)/2}p_iq_j .
\end{equation}
For \(F(t)=\sum_{ij}c_{ij}e^{it(i-j)}\), we have \(F(0)=1\)
and \(|F(t)|\le1\), by applying \(U\) to the rephased first
vector and pairing with the rephased second vector. Thus
\begin{align*}
 0\le a&=\int_{-\pi}^{\pi}\frac{1-\Re F(t)}{1-\cos t}
                                      \,\frac{dt}{2\pi}\\
       &=\sum_{ij}|i-j|\Re c_{ij}
        \le u+1+2\sum_{k\ge1} k e^{(1-k)/2}<u+16 .
\end{align*}
For the equality, symmetrize in \(t\). The quotient
\((1-\cos(dt))/(1-\cos t)\) is the square modulus of a
geometric sum of length \(|d|\). The upper bound corrects the
signed first moment on the diagonals \(j-i=k>0\) using
\eqref{entry} and \(\sum_i p_i q_{i+k}\le1\).

Multiply the nonnegative integrand by \(1-\cos(Lt)\).
Its integral is at most \(2a\). The Fourier coefficients of the
squared geometric sum at frequency \(l\) are \((|d|-|l|)_+\),
so the new integral is exactly
\(\sum_{ij}\min(|i-j|,L)\Re c_{ij}\). It follows that
\[
       \sum_{ij}(1-|i-j|/L)_+\,\Re c_{ij}
                    \ge 1-2a/L\ge\tfrac12 .
\]
Each diagonal has \(\sum_{i-j=d}\sqrt{p_iq_j}\le1\) by
Cauchy--Schwarz. This proves the correlation bound, and
\eqref{entry} gives the mass bound.
\end{proof}

We give the finite combinatorial estimates needed to use these levels.
For sets the notation \(jA\) denotes a sum of \(j\) copies.

We use the minimal-growth argument of Petridis
\cite[Proposition 2.1]{Petridis}.

\begin{lemma}\label{growth}
Let \(A,Z_0\) be finite nonempty sets in an abelian group.
Choose nonempty \(Z\subseteq Z_0\) minimizing
\(\lambda_0=|Z+A|/|Z|\). Then
\[
           |Z+A+C|\le\lambda_0|Z+C|
\]
for every finite \(C\).
\end{lemma}
\begin{proof}
Add the translates \(Z+c\) one by one. If the overlap of a new
translate with the preceding union is \(Z'+c\), the number of new
sums after adding \(A\) is at most
\(|Z+A|-|Z'+A|\le\lambda_0(|Z|-|Z'|)\).
Sum over the translates.
\end{proof}

\begin{lemma}\label{bsg}
If \(X\) has size \(m>0\) and additive energy
\(E(X)=\|\ind_X*\ind_X\|_2^2\ge\delta m^3\), \(0<\delta\le1\),
there is \(A\subseteq X\) with \(|A|\gg\delta m\) and
\(|A+A|\le C\delta^{-C}|A|\).
\end{lemma}
\begin{proof}
Use a bipartite graph on two copies of \(X\). Join pairs whose
difference occurs at least \(\alpha m\) times, \(\alpha=\delta/2\).
The discarded rows contribute at most \(\alpha m^3\) to the
energy, so at least \(\alpha m^2\) edges remain. Their differences
lie in a set of size at most \(m/\alpha\).
Call an ordered left pair bad if it has fewer than \(\beta m\)
common neighbours, where \(\beta=\alpha^2/100\).
For the neighbourhood \(R\) of a uniform right vertex, the mean
bad count in \(R^2\) is at most \(\beta m^2\), while
\(\E|R|^2\ge\alpha^2 m^2\).
Fix \(R\) with \(|R|^2\) minus fifty times the bad count at least
\(\alpha^2m^2/2\). Remove vertices with more than \(|R|/5\)
bad partners in \(R\). There remain at least \(9|R|/10\)
vertices, forming \(A\).

Any two vertices in \(A\) have at least \(|R|/2\) choices of an
intermediate left vertex good with both. Hence at least
\((|R|/2)(\beta m)^2\) walks of length four join them.
Choose one pair for each difference in \(A-A\). The ordered four
edge differences determine the endpoint difference by alternating
summation, hence determine the chosen pair and then the whole walk.
Thus
\[
            |A-A|\le\frac{(m/\alpha)^4}{(|R|/2)(\beta m)^2}.
\]
Apply Lemma~\ref{growth} with \(Z_0=-A\) and \(C=A\).
It gives \(|A+A|\le|Z+2A|\le(|A-A|/|A|)^2|A|\).
\end{proof}

\begin{cor}\label{extract}
For a complex unit vector on a finite abelian group put
\(b=1+\cU(f)\). There is a nonempty \(A\subseteq\supp f\) with
\[
 |A+A|\le e^{O(b)}|A|,\qquad
 |f(x)|\ge e^{-O(b)}|A|^{-1/2}\quad(x\in A).
\]
\end{cor}
\begin{proof}
Take \(U\) to be the Fourier transform. Let \(X,Y\) be the two
level sets from Theorem~\ref{rectangle}, of sizes \(m,l\).
Then \(m\asymp e^i p_i\), \(l\asymp q e^{-j}q_j\), so
\(ml\le qe^{O(b)}\). Cauchy--Schwarz gives
\(\sum_Y|\widehat {f_i}|^2\ge |c_{ij}|^2/q_j\ge e^{-O(b)}\).
Apply it once more and use Parseval with counting convolution,
\[
 \frac{e^{-O(b)}}{l}
 \le\sum_\chi|\widehat {f_i}(\chi)|^4
 =q^{-1}\|f_i*f_i\|_2^2\le q^{-1}e^{-2i}E(X).
\]
Since \(e^i\gg m\), this gives \(E(X)\ge e^{-O(b)}m^3\).
Lemma~\ref{bsg} supplies \(A\) of size at least \(me^{-O(b)}\).
On \(A\) one has \(|f|\ge e^{-(i+1)/2}\), and
\(p_i\ge e^{-O(b)}\), proving the claim.
\end{proof}

\section{The uncertainty estimate and its converse}\label{sec:equiv}

\begin{proof}[Completion of Theorem~\ref{main}]
Let \(A\) be given by Corollary~\ref{extract}. By monotonicity of
the test sum in \(|f|\),
\begin{equation}\label{transfer}
                  \cG(f)\le\cG(\ind_A)+O(b).
\end{equation}
We use the exterior estimate of \cite[Section 6, Corollary 6.1]{Walk},
also proved below at the end of Section~\ref{sec:walks}.
For a finite set of doubling \(K\), \(D=\log(2K)\), it gives a
translated proper symmetric convex coset progression of rank
\(O(D)\) and count at most \(n\exp(O(D\log(2+D)))\) containing at
least \(n\exp(-O(D\log(2+D)))\) original sites.
For the extracted set \(D=O(b)\). Proposition~\ref{capture}(2)
and \eqref{transfer} give
\[
                 \cG(f)\le C b\log(2+b).
\]
The witnessing test has rank \(O(b)\) since that proposition retains
the original rank bound. This proves \eqref{almost} for \(\cU(f)\ge1\).
If \(0<\cU(f)<1\), use \(k=\lceil1/\cU(f)\rceil\) copies.
Their joint uncertainty lies in \([1,2)\) by additivity of Shannon
entropy, and their loss is \(k\cG(f)\) by
Corollary~\ref{multiplicative}. Divide by \(k\). For zero uncertainty
take arbitrarily many copies in the preceding bound.

Assume \PFR. For the extracted set a most populated translate
captures a fraction \(e^{-O(b)}\), with rank \(O(b)\) and count
at most \(|A|\). Now \eqref{transfer} gives
\(\cG(f)\le C(1+\cU(f))\). Apply this to \(k\) independent copies
and let \(k\to\infty\) after division by \(k\). This proves
\eqref{linear}. Conversely apply \eqref{linear} to
\(v_A/\|v_A\|_2\). By \eqref{intro-chord} and
Corollary~\ref{chordloss},
\[
                    \cG(\ind_A)\le (2C_0+1/2)\log K.
\]
Use \eqref{setgoal} and Lemma~\ref{finite}.
\end{proof}

\begin{cor}\label{small}
For some absolute \(u_0>0\), if \(\cU(f)\le u_0\) and \(\|f\|_2=1\),
there are a subgroup \(H\), an element \(g\) and a character
\(\chi\) such that, for some \(|z|=1\),
\[
 \left\|f-z\chi\,|H|^{-1/2}\ind_{g+H}\right\|_2^2
                         \le C\cU(f).
\]
\end{cor}
\begin{proof}
Apply \eqref{almost} to \(f\) and to \(\widehat f\), which has
the same uncertainty. Both norms exceed \(\omega\) when \(u_0\)
is sufficiently small. By \eqref{bounds} both maxima are attained
in rank zero, since there are finitely many cosets. Let \(g+H\)
and \(\chi J\) be maximizing cosets in the group and its dual.
Then \(|f|\) and \(|\widehat f|\) are within \(O(\sqrt{\cU(f)})\)
in \(\ell^2\) of the respective normalized indicators, by expanding
the squared distance. In particular the projections \(P,Q\) to
the first coset in space and the second in frequency each discard
\(O(\cU(f))\) squared norm.

In fact \(J=H^\perp\). For \(h\) supported on \(g+H\), the
magnitudes of \(\widehat h\) are constant on \(H^\perp\)-cosets.
The proportion of any such coset in \(\chi J\) is at most
\(|J\cap H^\perp|/|H^\perp|\). Since \(\|QPf\|_2>1/\sqrt2\)
for small enough \(u_0\), this proportion must exceed \(1/2\),
forcing \(H^\perp\le J\). Reverse the roles using \(\|PQf\|_2\)
to get the other inclusion. Now \(Q\) is averaging over \(H\)
conjugated by modulation by \(\chi\), so it commutes with \(P\).
Their product projects onto the line of the displayed vector.
The total squared projection loss is \(O(\cU(f))\), and choosing
the phase proves the assertion.
\end{proof}

Massouli\'e \cite[Theorem 4]{Massoulie} proves a relative
\(\ell^1\) estimate under the support hypothesis
\(|\supp f|\,|\supp\widehat f|\le(1+\eps)q\).
Corollary~\ref{small} recovers that estimate and also controls
the squared \(\ell^2\) error under the weaker Shannon hypothesis.
Indeed the support hypothesis gives \(\cU(f)\le\log(1+\eps)\).
Normalize \(\|f\|_2=1\) and apply the corollary. The approximating
vector has at most \(O(\eps)\) of its squared norm off \(\supp f\).
Its transform has the same property off \(\supp\widehat f\).
Hence these supports have sizes at least
\((1-O(\eps))|H|\) and \((1-O(\eps))q/|H|\), respectively.
The product bound gives \(|\supp f|\le(1+O(\eps))|H|\).
Cauchy--Schwarz on the union of the physical supports gives
\(\ell^1\) error \(O(\sqrt{\eps|H|})\), which is
\(O(\sqrt\eps)\|f\|_1\) for small \(\eps\).

For a product \(f=\bigotimes_i f_i\) of unit vectors,
\eqref{almost} gives the stronger bound
\[
          \cG(f)\le C\sum_i\cU(f_i)\log(2+\cU(f_i)).
\]
In particular a uniform bound on the individual uncertainties
gives a linear estimate for the whole product, with no bound on
the number of factors.

\subsection{The entropy increment of a discrete law}

There is a second entropy formulation in which the source is
itself a probability law. It applies also to infinite discrete
groups, and it will allow us to compare \eqref{linear} with
inverse entropy power questions.

\begin{prop}\label{jump}
Let \(p\) be a finitely supported probability on a discrete abelian
group, \(X,X'\) independent of law \(p\), and
\(g=H(X+X')-H(X)\). Then
\[
                \cG(\sqrt p)\le Cg\log(2+g).
\]
The bound \(\cG(\sqrt p)\le C_1g\) for all these laws is
equivalent to \PFR.
\end{prop}
\begin{proof}
Write \(h=H(X)\), \(S=X+X'\), and let \(I,I',J\) be the
negative log probabilities of \(X,X',S\) in their respective
marginal laws. Then \(\E e^{I-J}\le1\), by summing the mass
function of \(S\) over the possible \(X\)'s at fixed \(X'\).
Hence \(\E(I-J)_+\le1\) and \(\E|I-J|\le g+2\).
Independence gives
\[
 \E|I-h|\le\E|I-I'|\le2(g+2),\qquad
 \E|J-h|\le3(g+2).
\]
Take \(b=20(g+2)\). With probability at least one half all
three information values are in \([h-b,h+b]\). Write \(E,F\)
for the corresponding sets of input and sum values. Each
has size at most \(e^{h+b}\), and at least \(e^{2h-2b}/2\)
ordered pairs from \(E\) sum into \(F\), by the upper bound
on their probabilities. Thus \(|E|\ge e^{h-b}/\sqrt2\) and
Cauchy--Schwarz gives additive energy at least \(e^{3h-5b}/4\).
Lemma~\ref{bsg} supplies a subset \(A\subseteq E\) of size at
least \(e^{h-O(b)}\) and doubling at most \(e^{O(b)}\).
On \(A\), \(\sqrt p\ge e^{-O(b)}/\sqrt{|A|}\).
The argument of \eqref{transfer} and the exterior estimate give
\(\cG(\sqrt p)=O(b\log(2+b))\), or \(O(b)\) under \PFR.
The increment adds on independent products, so the two tensor
arguments in the proof of Theorem~\ref{main} apply verbatim.
For the converse take \(p=U_A\), the uniform law on \(A\).
Then \(g\le\log K\) and \(\cG(\sqrt p)=\cG(\ind_A)\).
\end{proof}

\section{Reduction to a one-dimensional space of functions}\label{sec:extreme}

The cone of nonnegative positive definite functions has a
classical extremal problem. For the continuous radial setting
and the role of zeros on either side of the Fourier transform
see Jaming, Matolcsi and R\'ev\'esz \cite[Sections 3 and 4]{JMR}.
Here the group is finite. We use the elementary face structure
of the cone to reduce the covering assertion to a bound on
individual extreme rays.

Say that \(v\) is feasible if \(v\ge0\), \(\widehat v\ge0\) and
\(v(0)=1\). Then \(v\) is even and takes values in \([0,1]\).
Define
\[
 M(v)=\sum_x v(x),\quad R(v)=\frac{M(v)}{\|v\|_2^2},\quad
 R'(v)=\frac{|\supp v|}{M(v)} .
\]
We have \(1\le R(v)\le R'(v)\). Let \(\mathcal V(v)\) be the real
space of even functions \(w\) satisfying
\[
          \supp w\subseteq\supp v,\qquad
          \supp\widehat w\subseteq\supp\widehat v.
\]
For a symmetric set \(S\) containing zero let \(T_G(S)\) be
the largest mass \(M(v)\) of a feasible function supported in \(S\).
This maximum exists by compactness.

\begin{theorem}\label{ray}
Each of the following assertions, uniform over finite abelian groups,
is equivalent to \PFR.
\begin{enumerate}
\item Every feasible \(v\) satisfies
\(\cN(v)\ge\sqrt{M(v)}\,R(v)^{-C}\) for some absolute \(C>0\).
\item There exist \(c_1,C_1>0\) such that
\(\cN(v)\ge c_1\sqrt{M(v)}\,R'(v)^{-C_1}\)
whenever \(\dim\mathcal V(v)=1\) and \(M(v)=T_G(\supp v)\).
\end{enumerate}
\end{theorem}
\begin{proof}
For feasible \(v\), \(\|\widehat v\|_1=\sqrt q\), so the argument
of \eqref{intro-chord} gives
\(\cU(v/\|v\|_2)\le2\log R(v)\). Thus \eqref{linear} gives the
first assertion with \(C=2C_0+1/2\). This implies the second.

For the converse let \(S=A-A\). The \(n\) pairs
\((a+x,b+x)\), \(x\in A\), after choosing one representation
\(a-b\) of each difference, give \(|S|\le K^2 n\).
The function \(v_A\) is feasible, so \(T_G(S)\ge n\).
Take a maximizer \(v\). If \(\dim\mathcal V(v)>1\), choose a
nonzero \(w\) in that space with \(w(0)=0\). Both signs of a
sufficiently small perturbation preserve feasibility, so \(\sum w=0\).
Move in the positive direction until a coordinate of \(v\) or
\(\widehat v\) vanishes on its current support. This happens in
finite time since feasible functions are bounded by one.
No zero coordinate is lost. After finitely many steps the space
has dimension one. The final function still maximizes mass even
when the support constraint is reduced to its own support.
Thus \(R'(v)\le K^2\) and the second assertion implies
\(\cN(\ind_S)\ge e^{-O(D)}\sqrt n\).

We record a useful comparison which avoids a second adjustment of
progression size. With unnormalized convolution,
\[
 \ind_{A-A}\le n^{-1}\ind_{2A}*\ind_{-2A},
 \qquad
 \ind_{2A}\le n^{-1}\ind_{3A}*\ind_{-A}.
\]
For each inclusion translate a representation by each member of
\(A\). Since \(\cN(h*f)\le\|h\|_1\cN(f)\) by translation
invariance and the triangle inequality, it follows that
\begin{equation}\label{Sbound}
                  \cN(\ind_{A-A})\le K^4\cN(\ind_A).
\end{equation}
Here \(|3A|\le K^3 n\) follows by iterating Lemma~\ref{growth}
with \(Z_0=A\). This gives \eqref{setgoal} in finite groups and
Lemma~\ref{finite} finishes the proof.
\end{proof}

The proof also permits either \(R\) or \(R'\) on the class
\(\dim\mathcal V(v)=1\) without the maximizing condition.
Starting at \(v_A\) and choosing the sign of each perturbation to
make the mass nondecreasing then preserves all original Fourier
zeros. The one-dimensional condition says exactly that \(v\) is
an extreme point of the feasible polytope. Indeed a convex
decomposition preserves all zeros on both sides, so the two
summands must lie in \(\mathcal V(v)\), and the reverse direction
is the perturbation above.

The mass problem itself satisfies
\[
        T_{G_1\times G_2}(S_1\times S_2)=T_{G_1}(S_1)T_{G_2}(S_2).
\]
For a feasible \(V\) on the product, \(V(x,0)\) and
\(\sum_x V(x,y)\) are nonnegative with nonnegative transform
by summation and restriction on the dual. The first is one at
zero and the value of the second at zero is the mass of the
first. Normalize the second by this value to get the upper bound.
Products give equality.

\subsection{One Fourier eigenvalue}

On \(G\times\widehat G\) define \(\cF\) to be the unitary Fourier
transform followed by exchanging the two coordinates, identifying
\(G\) with its bidual. For a feasible \(v\) define
\[
              W(x,\chi)=v(x)\frac{\widehat v(\chi)}{\widehat v(1)} ,
\]
where \(1\) denotes the trivial character. Evenness gives \(\cF W=W\).
By Parseval, Corollary~\ref{multiplicative} and Proposition~\ref{dual},
\begin{equation}\label{self}
 W(0,1)=1,\qquad \sum W=q,\qquad
 \frac{q}{\|W\|_2^2}=R(v)^2,\qquad
 \frac{\cN(W)}{\sqrt q}=\frac{\cN(v)^2}{M(v)}.
\end{equation}
When \(\dim\mathcal V(v)=1\), \(W\) spans the real space of
separately even fixed functions supported in \(\supp W\).
Indeed the transform in the first coordinate of any such function
vanishes outside \(\supp\widehat v\) in that frequency, by the
fixed equation and inversion in the other variable. Hence each
column belongs to \(\mathcal V(v)\). The fixed equation determines
the other factor up to a constant. Thus a bound
\begin{equation}\label{fixed}
               \cN(W)/\sqrt q\ge c_2(\|W\|_2^2/q)^{C_2}
\end{equation}
on these separately even functions would suffice by
Theorem~\ref{ray}. The next statement removes the symmetry
restriction from the space in which uniqueness is required.

\begin{theorem}\label{extreme-fixed}
The assertion \PFR\ is equivalent to \eqref{fixed} with absolute
positive constants for every real \(W\ge0\) with \(\cF W=W\),
\(W(0,1)=1\), such that
\[
 \dim_{\R}\{F:G\times\widehat G\to\R:
              \cF F=F,\ \supp F\subseteq\supp W\}=1 .
\]
\end{theorem}
\begin{proof}
Any normalized nonnegative fixed vector has sum \(q\) by
evaluation at the origin. Its ordinary transform is nonnegative
and its entries are at most one. Under \PFR, Theorem~\ref{ray}(1)
on the product gives \eqref{fixed} for every such vector.

Conversely start with \(W_0\) from \eqref{self} for \(v_A\).
Decompose \(W_0\) as an average of extreme normalized nonnegative
fixed vectors \(W\). This is a finite polytope, and perturbing
within the real fixed space on the support shows as before that
its extreme points are exactly those in the statement. Every
summand vanishes outside \((A-A)\times\widehat G\). Write
\(m(W)=\sum_\chi W(0,\chi)\). By \eqref{self} and convexity,
\[
 \E m(W)=q/n,\qquad
 \E\|W\|_2^2\ge\|W_0\|_2^2\ge q/K^2,\qquad \|W\|_2^2\le q .
\]
Discarding \(m(W)>4K^2q/n\) loses at most \(q/(4K^2)\)
in the second expectation. Some remaining vector has
\(\|W\|_2^2\ge q/(2K^2)\).
The row sum \(x\mapsto\sum_\chi W(x,\chi)\) has nonnegative
Fourier transform, so every row has sum at most \(m(W)\).
Each row therefore has squared \(\ell^2\) norm at most \(m(W)\),
since the entries are in \([0,1]\). Theorem~\ref{fubini} gives
\[
     \cN(W)\le\sqrt{m(W)}\,\cN(\ind_{A-A}).
\]
Now \eqref{fixed} gives
\(\cN(\ind_{A-A})\ge e^{-O(D)}\sqrt n\).
Apply \eqref{Sbound}, \eqref{setgoal} and Lemma~\ref{finite}.
\end{proof}

\section{Choosing a subset before the Gaussian approximation}\label{sec:time}

The choice of the set on which to impose additive relations can
change the period of a Gaussian image. We now compare the norm with
a quantity in which the Gaussian is chosen \emph{after} the subset,
and in the least favourable way. The comparison holds for every
finite set, with no bound on its doubling.

\subsection{Mixed differences and the reciprocal peak}

Let \(\varnothing\ne B_0\subseteq A\). Choose nonempty sets
\(U,V\subseteq B_0\), with one anchor in each. In the free abelian
group on two disjoint copies of \(U,V\) set the anchors to zero
and impose all relations
\[
 [x]_1-[y]_2=[x']_1-[y']_2
          \quad\text{whenever }x-y=x'-y'.
\]
Call the resulting group \(E(U,V)\). Evaluation on the anchored
coordinates maps to \(G\). Choose arbitrary probability laws on
\(U,V\), with independent draws \(X,Y\). In \(E(U,V)\) take
the subgroup generated by the within-colour differences on their
positive supports. Reanchor the two supports at occupied points.
Write this subgroup as \(T\oplus\Lambda\), with \(T\) its torsion,
and give the free lattice the Euclidean structure in which
\begin{equation}\label{whitening}
      \operatorname{Cov}(\bar X)+\operatorname{Cov}(\bar Y)=I_r .
\end{equation}
Here bars denote the free coordinates of the reanchored labels.
The sum of covariances is positive definite on their span by
generation. Rank zero is allowed.

Write \(H_0\) for the image of \(T\), \(\psi\) for evaluation
of the free factor and \(\Gamma=\ker(\Lambda\to G/H_0)\).
Define a probability \(Q\) and a number \(V_Q\) by
\[
 Q=\mathcal L(U_{H_0}+\psi(Z)),\qquad
 \Pr(Z=z)=\frac{e^{-\|z\|^2}}{\Theta(\Lambda)},
\]
where \(\mathcal L\) denotes law,
\(\Theta(L)=\sum_{z\in L}e^{-\|z\|^2}\) and \(U_{H_0}\)
is independent and uniform. By shifted Gaussian maximality,
\begin{equation}\label{peak}
 V_Q=\frac1{\|Q\|_\infty}=\frac1{Q(0)}
               =|H_0|\frac{\Theta(\Lambda)}{\Theta(\Gamma)}.
\end{equation}
A change of splitting only changes
\(\psi\) by a map into \(H_0\). The metric in \eqref{whitening}
is unique up to isometry, so the law is intrinsic to the chosen
data. Put
\[
 V_*(B_0)=\sup_{U,V,X,Y} V_Q,\qquad
 K_{B_0}=\frac{|B_0+B_0|}{|B_0|}.
\]
It is important that the relations in \(E(U,V)\) are exactly
those generated by actual mixed differences. An arbitrary further
quotient could destroy a map to a second system of coordinates.

\begin{theorem}\label{patch}
For every finite nonempty subset of a discrete abelian group,
\begin{equation}\label{minmax}
 1+\cG(\ind_A)\asymp
 \min_{\varnothing\ne B_0\subseteq A}
 \left(1+\log\frac{nK_{B_0}}{|B_0|}
                    +\log_+\frac{V_*(B_0)}{n}\right),
\end{equation}
where \(\log_+ x=\max(0,\log x)\). The constants are absolute.
In particular \PFR\ is equivalent to the following assertion.
Every \(A\) has a subset of size \(ne^{-O(D)}\) or larger on which
\emph{every} choice in \eqref{peak} has \(V_Q\le ne^{O(D)}\).
\end{theorem}

\begin{proof}
First set \(b=1+\cG(\ind_A)\). By Proposition~\ref{capture}
there are at least \(ne^{-O(b)}\) points in a translate of a
\(2\)-proper progression \(H+\phi(L\cap C)\) of rank \(d=O(b)\)
with doubled count at most \(n\). On these points write
\[
                     x=x_*+h_x+\phi(z_x).
\]
The representation is unique. Moreover equal physical sums give
equal sums in \(H\oplus L\), by properness on the double.
The two-sided ellipsoid comparison of \cite[proof of Theorem 1.4]{Manners}
gives a centred ellipsoid \(E\) with
\[
        |H|\,|L\cap E|\le ne^{O(d)}
\]
such that a single translate of \(E\) contains the free parameters
of at least \(ne^{-O(b)}\) of the points. Let \(B_0\) consist of
these points. We have \(|B_0+B_0|\le n\) by the doubled count.
Take coordinates with \(E\) the ball of radius \(\sqrt d\) in
positive dimension, and use \(E=\{0\}\) in dimension zero.

Consider \emph{any} data defining \(V_Q\) on this subset.
The \(H\oplus L\) coordinates respect all mixed differences,
since these are pair-sum comparisons with the second operands
exchanged. After separate anchoring they give a homomorphism
from \(E(U,V)\) to \(H\oplus L\) through which physical evaluation
factors. On the subgroup generated by support differences the map
to \(L\) kills \(T\). Write \(M:\Lambda_{\R}\to L_{\R}\) for its
real linear extension on the free part. Then
\begin{equation}\label{trace-map}
 \tr(MM^*)=\tr\operatorname{Cov}(z_X)
              +\tr\operatorname{Cov}(z_Y)\le2d.
\end{equation}
The equality follows from \eqref{whitening}. For the inequality,
measure both second moments about the centre of the chosen
ellipsoid translate. There is no bound here on \(r=\rk\Lambda\).

Completing the square and using shifted maximality gives
\(\E e^{\langle t,Z\rangle}\le e^{\|t\|^2/4}\). By symmetry
and differentiation at zero, \(\operatorname{Cov} Z\preceq I_r/2\).
Consequently \(\E\|MZ\|^2\le d\). Under \(Q\) the physical point
is determined by \(MZ\in L\) and an element of \(H\), since the
evaluation factors as above. Comparing the law of \(MZ\) to the
Gaussian of weights \(\rho\) on \(L\) gives
\[
          \log V_Q\le H(Q)\le\log|H|+H(MZ)
                       \le\log(|H|\rho(L))+\pi d.
\]
The first inequality uses that \(Q(0)\) is its peak.
As in Proposition~\ref{capture}, at least half the unit Gaussian
mass on \(L\) belongs to \(E\), so
\(\rho(L)\le2|L\cap E|\). Thus \(V_*(B_0)\le ne^{O(b)}\).
This proves one direction, including uniformity over the laws.

For the converse let \(b\) be the expression in parentheses
for any choice of \(B_0\) with finite value. Use the untagged
set minimizer on \(B_0\) from Sections~\ref{sec:parity}
and~\ref{sec:lift} with a fixed absolute penalty \(\eta\).
Those sections are independent of this theorem. By
\eqref{parity-upper}, \eqref{setmin} and the atom bound at
the end of Section~\ref{sec:lift} we have such a pair with
\[
 r\le C(1+\log K_{B_0}),\qquad
 \max_x\Pr(X=x)\le e^{C(1+\log K_{B_0})}/|B_0|.
\]
For \(K_{B_0}=1\) one may also take the uniform laws on the full
coset. Their mixed group is finite, since all increments on the
subgroup are additive by the mixed comparisons.
At least half the first law has free coordinate within
\(\sqrt{2r}\) of its mean. These are \(ne^{-O(b)}\) distinct
originals. Subtract one of them. The differences lie in the image
of the ball of radius \(\sqrt{8r}\), with \(H_0\) included.
For each such image point \(h+\psi(z)\), pairing opposite kernel
vectors gives
\[
                  Q(h+\psi(z))\ge e^{-\|z\|^2}/V_Q .
\]
Thus one translate of \(Q\) puts at least \(e^{-O(b)}\) mass on
\(A\), since \(V_Q\le ne^b\). The same distinct contacts give
\(V_Q\ge ne^{-O(b)}\) by summing this lower bound. Now
\(\|Q\|_2^2\le1/V_Q\). Rescale \(\Lambda\) by \(1/\sqrt\pi\)
in Lemma~\ref{normalize} to get \(\cG(\ind_A)=O(b)\).
The minimum is finite since one may take a singleton.

Finally \(K_{B_0}\le Kn/|B_0|\). Combining \eqref{minmax}
with \eqref{setgoal} proves the last assertion.
\end{proof}

\subsection{Relative entropy at time one}
Let \(R\) denote the physical law of \(X-X'\) for an independent
copy \(X'\). The evaluation of the actual lifted difference and
the two bounds on \(Q\) in the preceding proof show that
\begin{equation}\label{kl}
 0\le \KL(R\Vert Q)-\log V_Q+H(R)\le2r .
\end{equation}
Indeed its lifted second moment is at most \(2r\).
If \(B_0\) has the property at the end of Theorem~\ref{patch},
then on that same subset \(\KL(R\Vert Q)=O(D)\) for every choice
with \(r=O(D)\) and maximum first atom \(e^{O(D)}/n\) or less,
since \(H(R)\ge H(X)\). Conversely a single choice with those
bounds and \(\KL(R\Vert Q)=O(D)\) suffices for the cover.
To see this, \(H(R)\le\log|A-A|\le\log n+2\log K\) gives
\(V_Q\le ne^{O(D)}\), and the last part of the proof applies.

This distinguishes two orders of selection. On the original set,
the fixed-penalty procedure can force \(V_Q/n\) to grow faster
than every power of \(K\), even on sets covered by polynomially
many cubes \cite[Theorem C]{Walk}. Theorem~\ref{patch} gives
a necessary and sufficient condition with a single preliminary
restriction, uniform even over subsequent choices of support.

The restriction can in fact be sought using only the pair
comparisons of \(A\). Form the abelian group with one generator
per site, set one generator to zero and impose precisely those
comparisons. Evaluation back into \(G\) shows that the generators
have the same cardinality and doubling as \(A\). For fixed
supports and laws, the mixed presentation and its covariance
are unchanged. Evaluation pushes the centred Gaussian forward,
so its mass at zero can only increase. A subset satisfying the
peak bound in this universal group therefore works in every
realization of the same pair table.

\section{Gaussian test entropy}\label{sec:law}

The norm of \(\sqrt p\) measures an arithmetic mean of test
values. A different quantity results if we first mix the tests
and then take a geometric mean. The logarithm of this second
quantity admits a useful decomposition under conditioning.

For a finite abelian group \(G\), let \(K_G\) be the closed
convex hull of the weights in Definition~\ref{test}, including
their rank factors. For a law \(p\) on \(G\) define
\begin{equation}\label{test-entropy}
 \mathsf B(p)=\min_{a\in K_G}\sum_{p(x)>0}p(x)\log\frac1{a(x)},
 \qquad
 L(p)=\mathsf B(p)-\tfrac12 H(p),\qquad
 \mathsf C(p)=\mathsf B(p)-H(p).
\end{equation}
We also evaluate these functionals on random variables.
A zero on the support has infinite cost. Compactness, lower
semicontinuity and the whole-group test give a finite minimum.
In general \(a\) is not a probability. Its mass is part of the
normalization in \eqref{atom}.

The downward closure
\(\mathcal A=\{v:0\le v\le a\text{ for some }a\in K_G\}\)
is a classical convex corner. Passing to it leaves the minimum
unchanged. Csisz\'ar, K\"orner, Lov\'asz, Marton and Simonyi
introduced the entropy of a convex corner and proved the
splitting of Shannon entropy between a corner and its anti-blocker.
For the classical results and their tensor product versions see
Boreland, Todorov and Winter \cite[Sections 6 and 7]{BTW}.
Here the anti-blocker consists of the functions \(f\ge0\)
such that \(\langle f,v\rangle\le1\) for all \(v\in\mathcal A\),
or equivalently \(\cN(f)\le1\). The two entropies are
\(\mathsf B\) and \(-\mathsf C\), and \(L\) is half their difference.

\subsection{Duality and conditioning}

The Gaussian tests on a product include lattices that mix the
two coordinates. To apply the splitting to this family we need
to control such tests on each fibre. Theorem~\ref{fubini} gives
this control for every group quotient, even when it admits no
homomorphic section. We give the duality argument first and
then derive the conditional inequality for these quotients.

\begin{prop}\label{polar-law}
For every law on \(G\),
\begin{align}
 \mathsf C(p)&=\max_{f\ge0,\ \cN(f)\le1}
                         \sum_{p(x)>0}p(x)\log f(x),\label{law-dual}\\
 0\le\cG(\sqrt p)&\le L(p)\le
              \tfrac12\min\{H(p),\log |G|-H(p)\}.\label{law-bounds}
\end{align}
The functions \(\mathsf B,\mathsf C\) are continuous, respectively
concave and convex. All three functionals in \eqref{test-entropy}
are invariant under affine group isomorphisms.
\end{prop}
\begin{proof}
For feasible \(f\) and \(a\in K_G\), Jensen gives
\(\E_p\log(fa/p)\le\log\sum_x f(x)a(x)\le0\).
At a minimizing \(a\), the right derivative towards any
\(a'\in K_G\) gives \(\sum_{p>0}pa'/a\le1\).
Hence \(f=p/a\) on the support and zero elsewhere is feasible
and attains equality. This proves \eqref{law-dual}.
For the lower bound in \eqref{law-bounds} use
\(f=\sqrt p/\cN(\sqrt p)\) there. For the upper bounds take
the mixture \(a=p\) of point tests and the whole-group test.

Concavity and convexity follow from the two optimizations.
On mixing two laws with probabilities \(t,1-t\), the two
nonnegative Jensen gaps add to the entropy of the mixture minus
the mean input entropy, at most
\(h_2(t)=-t\log t-(1-t)\log(1-t)\).
Two laws at variation distance \(t<1\) each decompose as a
common probability with weight \(1-t\) and a remainder with
weight \(t\). Apply the gap bounds and boundedness on this fixed
group to obtain continuity, including on faces. Affine isomorphisms
transport the tests in both directions.
\end{proof}

The middle inequality in \eqref{law-bounds} can be strict.
On \(\Z/2\Z\) take \(p=(9/10,1/10)\). The unique maximizing
weight for \(\sqrt p\) is the point test at zero. Indeed the
whole-group value is \(4/\sqrt{20}<3/\sqrt{10}\), and every
positive rank gives at most \(c/64\). This strict separation also
gives uniqueness in the closed convex hull. Equality in
\eqref{law-bounds} at this step would require a minimizing \(a\)
to maximize \(\langle\sqrt p,a\rangle\), by the Jensen argument,
whereas such a minimizer is positive on both points.

\begin{theorem}\label{law-chain}
For a surjection \(\pi:G\to Q\) with kernel \(K_0\) and
\(Z=\pi X\), regard \(X\mid Z=z\) as a law \(p_z\) on \(K_0\)
by subtracting any lift of \(z\). Then
\[
             L_G(X)\ge L_Q(Z)+\sum_z\Pr(Z=z)L_{K_0}(p_z).
\]
In particular \(L(X,Y)\ge L(X)+\E_x L(Y\mid X=x)\), with
equality for independent inputs.
\end{theorem}
\begin{proof}
Multiply an optimizer of \eqref{law-dual} for \(Z\) by an
optimizer on each occupied fibre, extending by zero on unoccupied
fibres. By Theorem~\ref{fubini} this product has norm at most one.
Taking expected logarithms proves the inequality for \(\mathsf C\).
The entropy chain rule gives the same conclusion for \(L\) and
\(\mathsf B\). On independent products, the product of minimizing
mixtures belongs to the joint convex hull by taking products of
tests and passing to limits. This proves the reverse inequality
for \(\mathsf B\).
\end{proof}

For a finite observation \(U\) of \(X\) put
\[
 J(X;U)=\E\mathsf C(X\mid U)-\mathsf C(X),\qquad
 T(X;U)=\mathsf B(X)-\E\mathsf B(X\mid U).
\]
Here and below expectation outside a functional means that it
is evaluated separately on each conditional law. The Jensen gaps
are nonnegative and satisfy
\begin{equation}\label{report-law}
 \begin{split}
 J(X;U)+T(X;U)&=I(X;U),\\
 \E L(X\mid U)-L(X)&=J(X;U)-\tfrac12 I(X;U)
                         =\tfrac12 I(X;U)-T(X;U).
 \end{split}
\end{equation}
In particular \(T(X;U)=\E\log(a_U(X)/a(X))\) for optimal
conditional and unconditional mixtures. All lattice and subgroup
choices may change with the observation.

We use the entropic Ruzsa distance
\[
 d(X,Y)=H(X'-Y')-\tfrac12\big(H(X)+H(Y)\big),
\]
where the primed variables are independent with the respective
marginals. To recall its basic properties, take independent
\(X,Y,Z\). The pair \(X-Z,Z-Y\) determines \(X-Y\), and given
\(X,Y\) still has entropy \(H(Z)\). Subadditivity gives
\(d(X,Y)\le d(X,Z)+d(Z,Y)\). Projection by a homomorphism
decreases distance because \(2d(X,Y)\) is the sum of the two
mutual informations of the inputs with their difference.
We also use
\begin{equation}\label{sum-diff}
 H(X+Y)\le H(X+Y-Z)\le H(X-Z)+H(Y-Z)-H(Z).
\end{equation}
The second inequality compares the information in \(Y\) before
and after adding \(X\) to \(Y-Z\). These are standard forms of
the entropic sumset inequalities \cite[Section 2]{Tao},
\cite[Sections 2 and 4]{GMT}.

\begin{cor}\label{lip}
For laws on the same finite abelian group,
\[
                         |L(X)-L(Y)|\le d(X,Y).
\]
\end{cor}
\begin{proof}
Take independent realizations. Apply \eqref{report-law} to
\(X-Y\) with observation \(Y\). Each conditional law is a
translate of \(X\), so
\[
 |L(X-Y)-L(X)|\le\tfrac12\big(H(X-Y)-H(X)\big).
\]
Condition instead on \(X\) and use reflection invariance. Add
the two bounds.
\end{proof}

The proof of Corollary~\ref{lip} uses only the splitting of
Shannon entropy into two concave parts invariant under translation
and reflection. In particular it applies to half the difference
of the entropies of any such standard corner and its anti-blocker.
The geometric content of the choice in \eqref{test-entropy}
enters through the quotient inequality and the following formula.

\subsection{The cost per letter}

\begin{prop}\label{type}
If \(p\) has denominator \(m\), let \(A_p\subseteq G^m\) consist
of words with exactly \(mp(x)\) copies of each letter \(x\). Then
\[
 \left|\cG(\ind_{A_p})-mL(p)\right|
 \le\tfrac12\big(mH(p)-\log|A_p|\big)
 \le\tfrac12|G|\log(m+1).
\]
\end{prop}
\begin{proof}
The product of \(m\) copies of an optimal mixture in
\eqref{test-entropy} has value \(e^{-m\mathsf B(p)}\) on the
whole type class. The product of \(m\) copies of an optimizer in
\eqref{law-dual} has value \(e^{m\mathsf C(p)}\) there and norm
one by Corollary~\ref{multiplicative}. Hence
\[
 |A_p|e^{-m\mathsf B(p)}\le\cN(\ind_{A_p})\le e^{-m\mathsf C(p)}.
\]
Take logarithms. Under \(p^{\otimes m}\) the prescribed counts
are a mode of the multinomial law. Indeed, transferring a count
from a surplus letter to a deficient one increases the probability
by the factorial formula. There are at most \((m+1)^{|G|}\)
types, giving the second inequality.
\end{proof}

In particular \(m^{-1}\cG(\ind_{A_{p_m}})\to L(p)\) for types
\(p_m\to p\) on a fixed group. The tests on the left may mix
all the coordinates of the word.

\begin{theorem}\label{law-pfr}
On all finite abelian groups one has
\begin{equation}\label{law-log}
 L(X)\le C d(X,X)\log(2+d(X,X)).
\end{equation}
The following assertions with absolute constants are equivalent:
\begin{enumerate}
\item \PFR\ in all abelian groups.
\item \(L(X)\le C_0d(X,X)\) on every finite abelian group.
\item \(L(X)+L(Y)\le C_1d(X,Y)\) on every finite abelian group.
\end{enumerate}
\end{theorem}
\begin{proof}
The triangle inequality gives \(d(X,X),d(Y,Y)\le2d(X,Y)\).
Thus (2) implies (3). For (3) implies (1), use
\(X,Y\) uniform on \(A\). Since \(|A-A|\le K^2n\), the
distance is at most \(2\log K\). Apply \eqref{law-bounds},
\eqref{setgoal} and Lemma~\ref{finite}.

To see (1) implies (2), put \(p=\cL(X)\), \(h=H(X)\),
\(d=d(X,X)\). Choose types \(p_m\to p\) and write \(A_m=A_{p_m}\).
Two independent uniform words of this type have joint frequencies
within \(m^{-1/4}\) of \(p_m\otimes p_m\) with probability tending
to one. Indeed conditional on one word each joint count is
hypergeometric with variance at most \(m\). Thus at least half the
pairs have differences in a union of types of total size at most
\(\exp(m(h+d+o(1)))\), by entropy continuity on this fixed group.
By Cauchy--Schwarz,
\[
 E(A_m)\ge |A_m|^3\exp(-m(d+o(1))).
\]
Lemma~\ref{bsg} gives a subset of relative size
\(\exp(-O(m(d+o(1))))\) and doubling \(\exp(O(m(d+o(1))))\)
or less, where the errors may be taken nonnegative.
By (1) a translate of a proper progression of the corresponding
rank and count covers an equally large fraction, after changing
the constants in the exponent. Apply Proposition~\ref{capture}(2)
to \(A_m\) with \(b=O(1+m(d+o(1)))\). Divide by \(m\) in
Proposition~\ref{type} and let \(m\to\infty\).

\emph{The unconditional estimate.}
Applying a logarithmic loss to words of length \(m\) would
introduce \(\log m\). Instead put \(b=1+d\). For \(S=X-X'\)
the information content estimates in the proof of
Proposition~\ref{jump} give
\[
 \E|-\log p(X)-h|+\E|-\log p_S(S)-h|=O(b).
\]
The same proof works with subtraction, since the maps on each
fixed input are injective. Choose the sets of input and output
points whose information contents lie within \(C b\) of \(h\),
each of probability at least \(0.99\). Write \(E\) for this output
set. Retain the input points \(x\) on the chosen level with
\(\Pr(x-X'\in E)\ge0.9\), obtaining a set \(A\) of mass at least
\(0.89\). Each \(x-x'\in A-A\) has at least \(c'e^{h-Cb}\)
representations in \(E-E\), using common partners in the input
level, of total probability at least \(0.79\). Consequently
\(|A-A|\le e^{h+O(b)}\), \(|A|\ge e^{h-O(b)}\), and
\(|A+A|\le e^{O(b)}|A|\) by Lemma~\ref{growth}.

The exterior estimate used in Section~\ref{sec:equiv} supplies
a subset \(B_0\subseteq A\) of size at least \(e^{h-O(w)}\)
in one progression of rank \(O(b)\) and count at most \(e^{h+O(w)}\),
where \(w=b\log(2b)\). List a feasible function in
\eqref{law-dual} on \(B_0\) in decreasing order, with values
\(f_k\). Apply Proposition~\ref{capture}(2) to the first \(k\)
sites inside the same progression. By monotonicity,
\[
 1\ge f_k\sqrt k\,\exp\{-O(w+\log(|B_0|/k))\}.
\]
Average the logarithm, using
\(\sum_{k\le m}\log(m/k)\le m\). This gives \(L(U_{B_0})=O(w)\)
by \eqref{law-dual}.

Let \(Y_A\) have the conditional law of \(X'\) on \(A\).
Revealing the indicator of \(X'\in A\) in addition to \(X-X'\)
gives \(I(X;X-Y_A)\le(d+\log2)/0.89\). Since
\(H(Y_A)=h+O(b)\), we obtain \(d(X,Y_A)=O(b)\).
Also \(d(Y_A,U_{B_0})=O(w)\) by the bound on \(|A-A|\).
The triangle inequality and Corollary~\ref{lip} give \(L(X)=O(w)\).
For \(0<d<1\) use \(\lceil1/d\rceil\) independent copies and divide
by their number, using Theorem~\ref{law-chain}. For \(d=0\) take
arbitrarily many copies.
\end{proof}

\section{Selecting a pair by one common parity quotient}\label{sec:parity}

Restricting a pair of supports can create new real-valued
homomorphisms. We will reward free rank in the minimization, but
rank itself need not vary continuously when an atom disappears.
Instead we test all binary quotients of the free part. The
resulting score agrees with rank at the optimum.

\subsection{Presentations and reports}

Let \((I,X),(J,Y)\) be independent, with finite labels \(I,J\)
called tags and values in a fixed finite set \(A\subseteq G\).
Tags with zero probability are omitted. Write \(X_i,Y_j\) for the
conditional variables, and put
\[
 h_X=H(X\mid I),\quad h_Y=H(Y\mid J),\quad
 h_-=H(X-Y\mid I,J),\quad d=h_--(h_X+h_Y)/2.
\]
Use one abelian group \(H\) with a generator for each site of
each tagged support. Set one anchor per support to zero. For
each fixed \(i,j\) impose all mixed comparisons
\[
 [x]_i-[y]_j=[x']_i-[y']_j\quad\text{if }x-y=x'-y'.
\]
Evaluation \(\psi:H\to G\) sends each generator to the site minus
its own anchor. Thus it reflects the comparisons within each
cell pair. All three conditional entropies are unchanged by
labelling. We write \(\widetilde X,\widetilde Y\) for these labels
whenever the distinction matters.

Write \(H=T_0\oplus\Lambda\), with \(T_0\) the torsion subgroup.
Set \(r=\rk\Lambda,\ M=\Lambda/2\Lambda\).
For \(V\le M^*\) write \(VX\) for evaluation of the free label
modulo two on \(V\), an element of \(V^*\). Define
\begin{equation}\label{parity-score}
 P=\min_{V\le M^*}
 \{\operatorname{codim}V+10[H(VX\mid I)+H(VY\mid J)]\}.
\end{equation}
All cells use the same \(V\). The formula also defines a score
for any two tagged binary variables in a common vector space.
Under a linear map \(f:M\to M'\) this score can only decrease.
For each old test \(V\) take \((f^*)^{-1}V\) in the new dual.
Its codimension is at most that of \(V\), and the new readings
are determined by the old ones.

A report consists of finite new tags \(U,W\), possibly randomized
independently in the two colours given the old tags and sites.
Set
\[
 b=I(X;U\mid I)+I(Y;W\mid J),\qquad
 j_-=I(X-Y;U,W\mid I,J).
\]
The refined presentation maps to the original one by subtracting
the new anchor within each old cell. On passing to torsion-free
quotients and reducing modulo two this is a linear map. Each old
test loses at most \(b\) in the sum of its reading entropies by
data processing. Translations within the refined cells leave those
entropies unchanged. Hence
\begin{equation}\label{report-cost}
       P_{\rm new}\ge P-10b,\qquad d_{\rm new}-d=b/2-j_- .
\end{equation}

As in the parity argument of \cite[Section 2]{Walk}, we have
\begin{equation}\label{parity-upper}
                         0\le P\le120d .
\end{equation}
Indeed, project to the free lattice. For two independent first
colour draws with fixed, independently drawn tags, their sum and
difference determine both free labels and have a common parity.
The entropy of that parity is at least the first parity entropy,
by conditioning on the second draw. It is at most the mutual
information between sum and difference. The mean self-distance
between the two first-colour cells is at most \(2d\) by projection
and the Ruzsa triangle through a random second-colour cell.
By \eqref{sum-diff} with a third first-colour draw the mean sum
increment above the mean input entropy is at most twice this
self-distance. Thus the mean mutual information is at most
\(6d\). Repeat for the other colour and take \(V=M^*\).

\subsection{Two choices of the objective}

We build on the penalized entropy minimization of
Raghavan \cite{Raghavan} and the mixed presentation of
\cite[Sections 1--4]{Walk}. In the latter the lifting threshold
depends on the doubling and a second optimization follows the
removal of sites. We use one objective with the additional term
\(-\lambda P\), retaining all its rank reward when we condition
the last steps of a walk.

We consider two minimizations, using the same presentation and
score. The first is over a prescribed nonempty finite set \(A\)
in any discrete abelian group. The second is over the whole of
a finite abelian group \(G\). With a fixed rank price \(\lambda>0\)
put
\begin{equation}\label{objectives}
 \begin{array}{ll}
 \text{set:}&F=d-\frac{\eta}{2}(h_X+h_Y),\\[2pt]
 \text{group:}&F=d-\epsilon\big(\E_i L(X_i)+\E_j L(Y_j)\big).
 \end{array}
 \qquad\text{Minimize } F-\lambda P .
\end{equation}
The costs \(L\) always refer to the original finite group.
Write \(\theta=\eta\) or \(\epsilon\), respectively,
\(a=(1+\theta)/2\) and \(\beta=a+10\lambda\).
Choose \(\lambda\) sufficiently small absolutely and then
\(0<\theta\le\theta_*\) sufficiently small. In particular
\(120\lambda<1/2\). For all reports, \eqref{report-law} and
\eqref{report-cost} give
\begin{equation}\label{Fchange}
             F_{\rm new}-F\le ab-j_- .
\end{equation}
Thus at any minimum \(j_-\le\beta b\). Comparing the set objective
with two independent uniforms on \(A\) gives
\begin{equation}\label{setmin}
 (1-120\lambda)d+\tfrac{\eta}{2}(2\log n-h_X-h_Y)\le2D .
\end{equation}

\begin{lemma}\label{attain}
Both minima in \eqref{objectives} are attained over finite tags.
\end{lemma}
\begin{proof}
Within each cell join two sites when their difference occurs
within a cell of the opposite colour. Report the connected
components on both sides. Every edge retains its witnessing edge.
The two component indices are determined by the old tags and
the mixed difference, since two representations are joined in
both colours. Thus \(j_-=b\) and the objective cannot increase.

For connected cells the presentation depends only on the two
families of support sets without multiplicity. Indeed copies of
one support have the same differences along each edge by using
one opposite witness. Following paths from a common anchor
identifies the generators. Conversely identifying duplicate
copies creates no new relation on the remaining generators.
There are finitely many families and a finite list of binary
tests for each.

Fix the second colour. Within each first support type preserve
the means of the cell entropy, the mixed difference entropy
averaged over the second colour, the entropy of each binary
reading, and in the group case the value of \(L\). A convex
combination of at most one more than the number of these scalars
suffices, by affine dependence. Keep the weight of the type
unchanged. Repeat on the second side. This preserves the objective
and bounds both tag counts in terms of \(A\) alone.

Pass to a convergent subsequence of a minimizing sequence with
fixed supports, multiplicities and anchors. On the surviving cells
the limiting presentation maps to the old one by reanchoring.
The entropies in each old test converge, with disappearing tags
contributing zero. By the linear map comparison the new score is
at least the limit of the old scores. The other terms are continuous
by Proposition~\ref{polar-law}, or by entropy continuity on finite
sets. Thus the minimum is attained.
\end{proof}

\subsection{Quotient entropies and removal of the tags}

A reading is a homomorphism on the presentation. At a minimum
report any reading on the two sides. Its difference is determined
by \(X-Y,I,J\), hence, for the readings \(U,W\),
\begin{equation}\label{quotient}
 H(U-W\mid I,J)\le\beta\big(H(U\mid I)+H(W\mid J)\big).
\end{equation}
We give two consequences that require only this inequality for
all readings, allowing a slightly larger coefficient \(\beta_1\).
Choose \(\beta<\beta_1<0.6\) sufficiently close to \(1/2\), with
a fixed positive gap from the upper bound on \(\beta\).

\begin{lemma}\label{quotientfacts}
Suppose \eqref{quotient} holds with coefficient \(\beta_1\).
In a binary quotient of dimension \(k\) generated by within-cell
differences the mean \(E=(H(U\mid I)+H(W\mid J))/2\) satisfies
\(E\ge k\log 2/4\). In any quotient, if the sum of the two average
probabilities of missing a cell mode is sufficiently small, both
readings are constant in every cell.
\end{lemma}
\begin{proof}
On the binary quotient let \(d_0\le(2\beta_1-1)E\) be the mean
distance. There is one subgroup \(S\) whose uniform law has sum of
average distances to the two colours at most \(C d_0\). To see this,
choose one first-colour cell with its self-distance plus both
mean distances at most \(5d_0\). Such a cell exists by averaging
and the triangle inequality through the other colour. Apply
binary entropic polynomial Freiman--Ruzsa
\cite[Theorem 1.8]{GGMT} to two copies of that cell and use the
triangle inequality again. The same subgroup is used for all tags.

Writing \(E'\) for the mean entropy modulo \(S\), the subgroup
formula \(H(U_i-U_S)=H(U_i\bmod S)+\log|S|\) gives
\[
 E'\le 2E'+\log|S|-E\le C d_0 .
\]
Choose \(C(2\beta_1-1)<1/2\). Then \(E'\le E/2\) and
\(\log|S|\le2E\). Iterate in the quotient, where all readings
are still available. If \(E>0\), \(S\) is nontrivial. At zero
entropy generation forces the remaining quotient to vanish.
Summing the logarithms of the orders gives \(k\log2\le4E\).

For the second assertion translate each cell mode to zero, with
exceptional probabilities \(p_i,q_j\) and averages \(p,q\).
Put \(s=p+q\) and \(H_*=2E\), now denoting the sum of the two
reading entropies in the given quotient. Each cell entropy is
at least the negative logarithm of its largest atom, so
\(H_*\ge s\). Given the difference, first reveal whether both
inputs were exceptional. This costs at most \(h_2(pq)\) on
average, where \(h_2\) is binary entropy in nats. On that event
revealing both values costs at most
\(qH(U\mid I)+pH(W\mid J)\) on average by independence.
Otherwise the difference determines whether there is an exception.
If there is one, its side determines the values. Its mean cost
is at most the average of
\[
 (p_i+q_j)h_2\left(\frac{p_i}{p_i+q_j}\right),
\]
with value zero at zero. This uses monotonicity of homogeneous
binary entropy in its two arguments. When both errors are at most
\(\sqrt s\), use \((p_i+q_j)\log2\) and the entropy lower bound
\(p_i\log(1/p_i)\) and its analogue. On the other pairs use
\(C\sqrt{p_iq_j}\), valid by boundedness of
\(h_2(t)/\sqrt{t(1-t)}\). For example
\[
 \E[\ind_{\{p_i>\sqrt s\}}\sqrt{p_iq_j}]
      \le p\sqrt q/s^{1/4}=o(s).
\]
All these costs total \(o(H_*)\) as \(s\downarrow0\).
But \eqref{quotient} requires conditional entropy at least
\((1-\beta_1)H_*\). This proves the assertion.
\end{proof}

For a nonzero test of dimension \(k\) the expression in
\eqref{parity-score} is at least
\[
                   r+(5\log2-1)k>r .
\]
Thus \(P=r\) with strict slack, and \(r\le120d\).
In fact the minimum can always be taken without tags.
Keep all cell laws and second-colour weights fixed. In the
relative interior of the first weight simplex the presentation
is unchanged. Near a minimizer the score remains \(r\), by the
strict inequalities for a finite list. Since \(F\) is affine
in these weights it is constant on the simplex. The set of
minimizing interior weights is closed relative to the interior
by continuity and open by the same strict inequalities at each
minimum. Hence it is the entire interior. At a vertex the
limiting argument in Lemma~\ref{attain} gives a minimizer.
Repeat on the other side. Thus each cell pair alone minimizes,
and every minimizer among untagged pairs also minimizes over
all tagged pairs.

\section{Refinement and a constant Fourier threshold}\label{sec:lift}

Write \(H=T_0\oplus\Lambda\) for the presentation of a minimizing
pair. Use the Euclidean structure on the free part in which
\[
 \E_i\operatorname{Cov}(\overline X_i)+
 \E_j\operatorname{Cov}(\overline Y_j)=I_r .
\]
This is possible since the within-cell differences generate.
For an additive character \(\chi:H\to\T=\R/\Z\) write
\[
 s_X(\chi)=1-\E_i|\E e^{2\pi i\chi(\widetilde X_i)}|^2
\]
and similarly for \(Y\).

\begin{theorem}\label{lift}
Fix a sufficiently small absolute \(\lambda>0\). For either
minimization the following bounds hold with constants independent
of the group, supports, number of cells and \(0<\theta\le\theta_*\).
\begin{enumerate}
\item Given deterministic reports of total conditional entropy \(b\),
one can refine them to reports of total conditional entropy at most
\(Cb\), including the initial reports, such that the map
\(\pi:H'\to H\) from the final presentation satisfies
\[
 \rk\ker\pi+\rk\operatorname{coker}\pi\le Cb .
\]
If \(b<c_1\) the map is onto with finite kernel.
\item In the original presentation, simultaneously for all characters,
\begin{equation}\label{lifted}
 s_X(\chi)\le c_2\ \Longrightarrow\
 \chi|_{T_0}=0,\qquad
 \min_{\xi\bmod\Lambda^*=\chi|_\Lambda}\|\xi\|^2\le C s_X(\chi).
\end{equation}
The same implication holds for \(Y\).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Refinement.}
After the prescribed reports, repeatedly report any reading
violating \eqref{quotient} with coefficient \(\beta_1\) on the
current presentation. This terminates since each step strictly
refines finite partitions. Write \(b_*\) for total entropy.
By \eqref{Fchange} the total change in \(F\) is at most
\(ab-(\beta_1-a)(b_*-b)\). By optimality and
\eqref{report-cost} it is at least \(-10\lambda b_*\). Hence
\[
 b_*\le\frac{\beta_1 b}{\beta_1-a-10\lambda}.
\]
The two endpoint scores equal their ranks by Lemma~\ref{quotientfacts},
so \(\lambda(r'-r)\le ab\). A free quotient of the cokernel
of rank \(k\), reduced modulo two, is a binary quotient of
the original presentation constant on every final cell.
Its two reading entropies sum to at most \(b_*\), so
\(k\le2b_*/\log2\). Since \(\rk\ker\pi=r'-r+k\), this proves
the rank bound. On the entire cokernel the original reading
entropies also sum to at most \(b_*\). For sufficiently small
\(b\) the second assertion of Lemma~\ref{quotientfacts} and
generation make this cokernel trivial. The rank bound then
makes the kernel finite. In particular every real reading on
the first reported cells, restricted and reanchored on the final
cells, factors through \(H\).

\emph{One-sided contraction.}
For a probability \(R\) on the positive support of cell \(i\),
\begin{equation}\label{sdpi}
 \E_j \KL(R-Y_j\Vert X_i-Y_j)\le\beta\KL(R\Vert X_i),
\end{equation}
where subtraction denotes independent convolution with a reflection.
In cell \(i\) use the binary experiment with posterior \(R\)
of small probability \(t\), and complementary posterior
\((X_i-tR)/(1-t)\). The complementary input divergence is
\(O(t^2)\) for these fixed finite laws. Apply \(j_-\le\beta b\),
divide by \(t\Pr(I=i)\) and let \(t\downarrow0\).
Mixed labels give the identical comparison on \(H\).

In fact \(\beta\) can be replaced by \(a\). For sufficiently
small \(t\) every old nonzero test still has value greater than
\(r\) on the refined labels mapped back to the old space, since
it loses at most \(10b\). Thus the refined score is at least
\(r\), so optimality gives \(j_-\le ab\) for this experiment.
We use this improvement for the alternating sums below.

\emph{Comparison of phases.}
For clarity, linearizing \eqref{sdpi} at a perturbation
\(R=(1+t f)X_i\), with \(\E f(X_i)=0\), bounds the squared
norm of conditional expectation of an input score given the
mixed difference and both tags by \(\beta\) times its squared
norm. Indeed the output density ratio is one plus \(t\) times
that conditional expectation, and the quadratic coefficient
in divergence is half its second moment. Sum over cells.
For the adjoint, centre outputs in each tag pair and inputs
in each cell. The adjoint sends a centred output to its
conditional mean given the input site and input tag, averaging
over the opposite tag. This mean is already centred in each
input cell, so the same bound holds for the adjoint. It holds for complex
scores by treating the two parts separately.

Set \(s=s_X(\chi),t=s_Y(\chi)\). Rotate the phases in each
cell so their means are nonnegative, choosing the rotation
arbitrarily at zero mean. Their product with the second phase
conjugated is a function of the mixed difference and tags.
After centering in each tag pair its squared norm is \(s+t-st\).
Conditioning on the second site and its tag gives squared norm
\(t(\E_i|\E e^{2\pi i\chi(\widetilde X_i)}|)^2\).
Consequently \(t(1-s)^2\le\beta(s+t-st)\), so \(t=O(s)\)
for small \(s\).

Represent each rotated phase by its principal turn in
\([-1/2,1/2)\). Report its bin in the partition of this interval
into seventeen equal half-open intervals. The central bin is
centred at zero and no bin crosses the cut. The turns have total
second moment \(O(s)\) since their absolute values are bounded
by a constant times the chord lengths from one. The probability
outside the central bin is \(O(s)\). Thus the total entropy
is \(O(s\log(e/s))\), interpreted as zero at zero. In each
pair of bins, real differences representing the same mixed
difference agree, because their discrepancy is integral and
less than \(2/17\) in absolute value. The principal turns after
reanchoring therefore define a real reading on the reported
presentation. Apply part (1) with \(s\) small. The reading on
the final presentation descends to a real homomorphism on \(H\).
Its reduction equals \(\chi\) since the final within-cell
differences generate \(H\). In particular \(\chi\) kills \(T_0\).

\emph{Size of the real lift.}
For any nonconstant compatible real reading \(U_i,V_j\),
center in each original cell and normalize the largest cell
standard deviation to one. Write \(q(t)\) for the largest
two-sided tail probability at \(t\). Condition a maximizing
cell on its tail beyond \(2t+10\). With probability at least
\(0.99\) the opposite reading has magnitude at most ten, in
every opposite cell. The old probability of an absolute
difference greater than \(2t\) was at most \(2q(t)\).
By \eqref{sdpi} and binary data processing,
\[
 .99\log(1/(2q(t)))-\log2
       \le \beta\log(1/q(2t+10))
\]
when the conditioned tail is nonempty and \(t\ge2\).
Thus \(q(2t+10)\le C q(t)^{.99/\beta}\).
Start at a large absolute \(t_0\) using \(q(t_0)\le t_0^{-2}\).
Along \(t_{k+1}=2t_k+10\) the log reciprocal grows at least
as \(c(.99/\beta)^k\), giving an absolute fourth moment bound
in every cell.

If a first cell \(i\) attains variance one, regress its reading
on the difference with each opposite cell. The linearized
inequality gives
\[
       \E_j(1+\operatorname{Var} V_j)^{-1}\le\beta.
\]
Thus the average opposite variance is at least \(1-\beta\).
The symmetric statement holds when the maximum is on the other
side. Two independent draws sharing the opposite tag therefore
have absolute reading difference at least \(c_3>0\) with
probability at least \(c_3\), by Cauchy--Schwarz on the squared
difference and the fourth moment bound.

Apply this to the real lift before and after normalization.
Two draws sharing an original tag have unequal final reports
with probability at most \(b_*\) on average, since
\(1-\sum p_i^2\le H(p)\). On equal reports their original
real difference equals the difference of the principal turns.
Its squared integral over this event is \(O(s)\). Choose
\(c_2\) so that \(b_*<c_3/2\). The unnormalized maximum standard
deviation is then \(O(\sqrt s)\). The sum of the mean conditional
variances is the squared Euclidean norm of the lift by whitening.
This proves \eqref{lifted}, including the trivial constant case.
\end{proof}

For the untagged set minimizer there is also a maximum atom bound.
The score is locally constant at fixed positive supports by strict
slack. Differentiating \(F\) at an occupied \(x\) and subtracting the
mean derivative gives
\[
 \E_Y[-\log p_{X-Y}(x-Y)]
       =H(X-Y)+a\big(-\log p_X(x)-H(X)\big).
\]
The left side is at least \(H(Y)\) by nonnegativity of divergence.
Use \eqref{setmin} to get \(\max p_X\le e^{O(D/\eta)}/n\),
and likewise for \(Y\). The group objective, in contrast, will
be used without any atom bound.

\section{A preliminary restriction from one difference}\label{sec:restrict}

Apply the set minimization with \(\eta\) fixed absolutely.
For any tagged minimizer define \(H_0=\psi(T_0)\), and let
\(Q\) be the image under evaluation of an independent uniform
on \(T_0\) and a lattice Gaussian of weights \(e^{-\|z\|^2}\).
Put \(V=1/Q(0)\). As in \eqref{peak}, pairing opposite kernel
vectors gives
\begin{equation}\label{fibre}
              V^{-1}e^{-\|z\|^2}\le Q(h+\psi z)\le V^{-1}
                  \quad(h\in H_0,\ z\in\Lambda).
\end{equation}
Let \(R\) be the law of \(X-X'\) for two independent draws
conditional on the same first tag, averaged over that tag.
Its entropy lies between \(h_X\) and \(\log|A-A|\), and its
lifted free second moment is at most \(2r\). Thus
\begin{equation}\label{time1}
             \KL(R\Vert Q)=\log(V/n)+O(D).
\end{equation}

\begin{theorem}\label{preliminary}
There is \(A'\subseteq A\) with \(|A'|\ge ne^{-O(D)}\) such that,
in the notation of Section~\ref{sec:time},
\[
                          V_*(A')\le e^{O(D)}V .
\]
In particular a bound \(V\le ne^{O(D)}\) for the set minimizer
would imply \PFR.
\end{theorem}
\begin{proof}
Put \(Z=X-Y\) in \(G\). Since either operand determines the
other given the difference,
\[
 H(X\mid I,J,Z)=h_X+h_Y-h_-\ge\log n-O(D).
\]
The conditional mean squared free distance from the first-cell
mean averages to at most \(r\). Choose \(i,j,z\) so that both
the conditional entropy deficit from \(\log n\) and this second
moment are at most four times their respective mean bounds.
A zero mean forces the corresponding nonnegative quantity to
vanish. Keep the sites on this row within distance \(\sqrt{8r}\)
of the first-cell mean. They have conditional mass at least
one half. If there are \(l\) such sites then
\[
           H(X\mid i,j,z)\le\log2+\tfrac12\log(l\,n).
\]
Thus these sites form a set \(A'\) of the stated size.

On \(A'\) the label \(f(x)=[x]_i\) is a Freiman map.
Indeed write \(g(y)=[y]_j\) and \(w=f(x)-g(x-z)\), constant
on the row. For \(x,u\in A'\),
\[
                f(x)-f(u)=f(x)-g(u-z)-w
\]
depends only on \(x-u\) by the mixed relations. Thus for
any presentation contributing to \(V_*(A')\), sending both
colours to their \(f\)-values minus their new anchor values gives
a homomorphism to \(H\) respecting evaluation. As in
\eqref{trace-map} the linear map \(M\) on free parts satisfies
\(\tr(MM^*)\le16r\), since both new laws have images in the
chosen ball before reanchoring. Torsion maps to torsion.
The new Gaussian has free covariance at most half the identity.
Consequently at least half the new physical law belongs to the
image of the old ball of radius \(4\sqrt r\) including its
period. By \eqref{fibre} that image has at most \(e^{16r}V\)
points. The new peak is therefore at least \(1/(2e^{16r}V)\).
Apply Theorem~\ref{patch} and \(K_{A'}\le Kn/|A'|\).
\end{proof}

\subsection{Cyclic coordinates and the type-class examples}

Suppose \(G\) embeds in a product of cyclic groups of orders
\(q_j\), with coordinate characters \(\chi_j\) in turns.
Set \(s_j=s_X(\chi_j\psi)\). Then
\begin{equation}\label{cyclic}
 \log V\le H(Q)\le\sum_j\log(1+C q_j\sqrt{s_j})
                    +O\bigl(|\{j:s_j>0\}|\bigr).
\end{equation}
For \(s_j\le c_2\), Theorem~\ref{lift} kills the period in that
coordinate, and the turn is the reduction modulo one of a real
variable of second moment \(O(s_j)\) by the Gaussian covariance
bound. The least absolute residue therefore has second moment
\(O(q_j^2s_j)\). Adding independent unit cell noise and comparing
with a real Gaussian of the same variance gives the displayed
entropy bound, taking zero entropy at \(s_j=0\). For larger
\(s_j\) use the whole cyclic group. Sum the marginal bounds.

Consider now the sets of \cite[Theorem C and its proof]{Walk}
in \(\F_p^m\) at a fixed penalty \(\eta_{\rm old}\) in that
construction. Their two properties needed here are
\[
 \log n=(m/2)\log p+O_{\eta_{\rm old}}(m),\quad
 \sum_j |x_j|_p^2=O_{\eta_{\rm old}}(mp)\quad(x\in A),
 \qquad D\asymp_{\eta_{\rm old}}m ,
\]
where \(|\cdot|_p\) denotes least absolute residue.
Comparing the phase in each coordinate to one before anchoring
gives \(\sum_j s_j\le C_{\eta_{\rm old}}m/p\), by the chord
bound for variance. Concavity in \eqref{cyclic} yields
\[
                 \log V\le(m/2)\log p+O_{\eta_{\rm old}}(m)
                            \le\log n+O_{\eta_{\rm old}}(D).
\]
This holds for every minimizer of our set objective, without
specifying any coordinates in that objective. Theorem~\ref{preliminary}
therefore gives one subset on which the peak estimate holds
for all mixed presentations, even if a different penalty is
subsequently chosen. The original fixed-penalty objective of
\cite{Walk} has no parity term and can force an unbounded
ratio in \eqref{time1} after division by \(D\).

\section{Alternating sums and entropy growth}\label{sec:walks}

Fix an untagged minimizer of either problem in \eqref{objectives}.
Take independent pairs of independent operands, alternating in law as
\[
 (U_1,V_1),(U_2,V_2),\ldots\quad\sim\quad
 (X,Y),\ (-Y,-X),\ (X,Y),\ (-Y,-X),\ldots .
\]
Write \(S_i,T_i\) for the two running totals and use tildes for
their versions in the presentation \(H\), including the signs.
Evaluation recovers each physical variable up to a fixed translation.
Put \(h=(H(X)+H(Y))/2\) and
\[
 b_i=d(\widetilde S_i,\widetilde T_i),\quad
 G_i=\tfrac12(H(\widetilde S_i)+H(\widetilde T_i))-h,\quad
 W_k=\widetilde S_{2k},\quad g_k=H(W_k)-h .
\]
Thus \(W_k\) is a sum of \(k\) independent copies of the lifted
difference, and \(\widetilde T_{2k}\) has the law of \(-W_k\).
We have \(b_1=d,\ G_1=0,\ g_1=d\).

\begin{lemma}\label{retention}
For \(i\ge2\) condition the last operands on their respective
lifted totals, using the totals as tags. Undo the signs and
interchange if necessary to return to the original supports.
These competitors have score at least \(r\). Write \(b_i^c\)
for their mean distance. Then
\begin{align}
 b_i^c-d&\ge-\theta(G_i-G_{i-1}),\label{retained}\\
 b_{i-1}+d-b_i-b_i^c
 &=I(\widetilde U_i-\widetilde V_i;\widetilde S_i,\widetilde T_i
                  \mid\widetilde S_i-\widetilde T_i).\label{chain-exact}
\end{align}
The statements also hold throughout with physical totals and
operands, using their respective distances and entropy gains.
\end{lemma}
\begin{proof}
The preceding operand in the same column has opposite sign
and colour. Observing the column total therefore amounts to
observing a mixed difference up to sign and adding independent
noise. This works also in the lift, since the mixed difference
determines its lifted value. For any binary reading of the
last operand, average \eqref{sdpi} with the improved coefficient
\(a\) over the posteriors given the reading. The information
in the observation about the reading is at most \(a\) times
its entropy, by data processing. Thus a test of dimension \(k\)
on the old space retains at least \((1-a)k\log2/2\) in the sum
of its two reading entropies, by Lemma~\ref{quotientfacts}.
Since \(5(1-a)\log2>1\), the old space still has score \(r\).
The comparison under reanchoring gives the assertion for the
new presentation.

Consequently the competitors cannot decrease \(F\). Their
total loss of input entropy is \(2(G_i-G_{i-1})\), since given
the last operand the total is a translate of the preceding
total. This proves \eqref{retained} in the set case. In the
group case the decrease of the sum of the two costs \(L\) is
at most \(G_i-G_{i-1}\) by \eqref{report-law} applied to the
physical operands with the indicated observations.

Identity \eqref{chain-exact} is the exact remainder in entropic
fibring \cite[Section 4]{GMT}, applied to addition. In detail,
the preceding and last differences are
independent. Replace the former by their sum, an invertible
change of the pair. In the joint entropy, conditioning the
last difference on both totals instead of their difference loses
exactly the displayed information. The two columns remain
independent under their separate conditionings. The conditional
last difference has the same entropy in either group by the
mixed relations. Subtract the corresponding two half sums of
input entropies, which agree before and after the invertible
changes within each column.
\end{proof}

Telescope to obtain \(b_i\le d+\theta G_i\). At even times this gives
\begin{equation}\label{growth-walk}
 g_{2k}-g_k=b_{2k}\le d+\theta g_k,\qquad
 g_k\le d\sum_{j=0}^{\lceil\log_2 k\rceil}(1+\theta)^j .
\end{equation}
The second inequality follows by iteration and monotonicity of
entropy under independent addition. In particular the fixed
price \(\lambda\) does not appear in the growth exponent.

\subsection{Comparison of collision probabilities}

Put \(\Theta_t(L)=\sum_{z\in L}e^{-\|z\|^2/t}\).
Let \(Z_t\) on \(H\) have independent uniform torsion and free
weights proportional to \(e^{-\|z\|^2/t}\). Put
\[
 Q_t=\cL(\psi Z_t),\quad N(t)=|T_0|\Theta_t(\Lambda),\qquad
 V(t)=|H_0|\Theta_t(\Lambda)/\Theta_t(\Gamma),
\]
with \(H_0=\psi(T_0)\), \(\Gamma=\ker(\Lambda\to G/H_0)\).
The peaks are \(1/N(t)\) and \(1/V(t)\).
Write \(\varphi\) for a probability Fourier transform, the
expectation of the character in multiplicative notation.

\begin{lemma}\label{collision-heat}
Let \(B_0\) be any independent random step on \(H\) and let \(t\ge2\)
be integral. The collision probability of the sum of \(B_0\)
and \(t-1\) independent copies of \(\widetilde X\) is at most
\[
 \frac{e^{Cr}}{N(t)}+e^{-c_2(t-1)}\|\cL(B_0)\|_2^2 .
\]
After evaluation the same bound holds with \(V(t)\) and
\(\cL(\psi B_0)\) in place of \(N(t)\) and \(\cL(B_0)\).
Additional independent summands are allowed.
\end{lemma}
\begin{proof}
Use Parseval with probability Haar measure on the dual of the
group in question. In the physical case pull its characters
back to \(H\). On \(s_X>c_2\) keep the factor for \(B_0\) and
use \((1-s_X)^{t-1}\le e^{-c_2(t-1)}\). Elsewhere take the
representative \(\xi\) in \eqref{lifted}. For small absolute
\(\alpha>0\), Poisson summation gives
\[
 \varphi_{Z_{\alpha t}}(\chi)
 =\frac{\sum_{\gamma\in\Lambda^*}
        e^{-\pi^2\alpha t\|\gamma+\xi\|^2}}
       {\sum_{\gamma\in\Lambda^*}e^{-\pi^2\alpha t\|\gamma\|^2}}
 \ge e^{-\pi^2\alpha t\|\xi\|^2}
 \ge(1-s_X)^{t-1}.
\]
The first inequality pairs \(\gamma,-\gamma\). The transform
is nonnegative everywhere, vanishing on characters nontrivial
on the torsion. Its full integral is the corresponding peak at
temperature \(\alpha t\). Use
\(\Theta_t(\Lambda)\le\alpha^{-r/2}\Theta_{\alpha t}(\Lambda)\)
by Poisson summation and \(\Theta_{\alpha t}(\Gamma)\le
\Theta_t(\Gamma)\). This gives coefficient one at rank zero.
\end{proof}

\begin{theorem}\label{set-time}
In the set problem choose \(\eta=\eta_0/\log(2+D)\) for a
sufficiently small absolute \(\eta_0>0\).
Let \(q_t,q_t^{\rm phys}\) be the collision probabilities of
a sum of \(t\) independent copies of \(\widetilde X\), before
and after evaluation. Let \(R_t\) be the physical law of the
difference of two independent such sums. For all integers
\(t\ge C D\log(2+D)\),
\[
 |\log(q_t N(t))|+|\log(q_t^{\rm phys}V(t))|
                 +\KL(R_t\Vert Q_t)=O(D).
\]
Here the step atom bound is \(e^{O(D\log(2+D))}/n\).
For fixed \(\eta\) the step bound is \(e^{O_\eta(D)}/n\)
and the comparison holds whenever \(t\ge2\) and
\begin{equation}\label{time-condition}
 t\ge C\left(1+D/\eta+
             d\sum_{j=0}^{\lceil\log_2 t\rceil}(1+\eta)^j\right).
\end{equation}
\end{theorem}
\begin{proof}
By entropy monotonicity and \eqref{growth-walk},
\[
 -\log q_t\le H(W_t)=h+g_t\le\log n+
                   d\sum_{j=0}^{\lceil\log_2 t\rceil}(1+\eta)^j .
\]
Apply Lemma~\ref{collision-heat} with \(B_0=\widetilde X\).
Its error in both groups is at most \(e^{-c_2(t-1)+O(D/\eta)}/n\)
by the atom estimate of Section~\ref{sec:lift}. Under
\eqref{time-condition} this is at most \(q_t/2\), and
\(q_t\le q_t^{\rm phys}\). This proves the upper bounds.

To verify the time assertion for the variable penalty let
\(t_0=\lceil C' D\log(2+D)\rceil\) and \(l=\lceil\log_2 t_0\rceil\).
Then \((1+\eta)^{l+1}\ll (2C')^{\log_2(1+\theta_*)}\)
by \(\eta\log(2+D)=\eta_0\).
The exponent is less than one, so \eqref{setmin} makes
\eqref{time-condition} hold at \(t_0\) with any prescribed extra
constant factor by taking \(C'\) large. For \(2^j t_0\le t\le
2^{j+1}t_0\) the series is at most
\((1+1/(l+1)+\eta)^{j+1}\) times its initial value, since
each successive ratio of partial sums is \(1+\eta\) plus the
reciprocal of the previous sum. The base is at most two.

The peak of \(R_t\) is \(q_t^{\rm phys}\) by Cauchy--Schwarz.
Its lifted free second moment is at most \(2tr\). The scaled
version of \eqref{fibre} therefore gives
\[
 -\log q_t^{\rm phys}\le H(R_t)\le
 H(R_t)+\KL(R_t\Vert Q_t)\le\log V(t)+2r.
\]
Together with the upper bound and \(r=O(D)\) this proves both
remaining physical estimates. The identical argument before
evaluation gives the other lower bound.
\end{proof}

At this time the growth estimate gives only
\(\log(V(1)/n)=O(D\log(2+D))\), since
\(V(1)\le N(1)\le N(t_0)\) and
\(\log N(t_0)\le H(W_{t_0})+O(D)\). For the lower bound,
\(H(X)\le H(X-X')\le\log V(1)+2r\) by \eqref{fibre}
and the trace estimate, so \eqref{setmin} suffices.
The shorter comparison time alone does not remove the logarithm.

This also gives a second proof of the exterior estimate used
in Section~\ref{sec:equiv}, independent of the group problem
and of all uncertainty estimates. Indeed the atom bound gives
at least \(ne^{-O(D\log(2+D))}\) distinct contacts after
restricting the first law to a free ball of radius \(\sqrt{2r}\)
about its mean. Subtract one contact. Every remaining difference
has probability at least \(e^{-8r}/V(1)\) under \(Q_1\) by
\eqref{fibre}. In the presentation the ball of radius \(\sqrt{8r}\)
including torsion has at most \(e^{8r}N(1)\) parameters.
The preceding upper estimate on \(N(1)\) and the properization
in Lemma~\ref{adjust} give the required count and capture.
For the rank, the phase construction there adds at most one axis
before the size adjustment, so the resulting rank is \(O(D)\).
This proof uses only the set case of Sections~\ref{sec:parity},
\ref{sec:lift} and~\ref{sec:walks}, together with the elementary
entropy identities preceding Corollary~\ref{lip}.

\section{Stopping without an atom bound}\label{sec:stop}

Let \(-\delta_G\) be the minimum in the group problem of
\eqref{objectives}. Point masses give \(\delta_G\ge0\).
For a fixed sufficiently small \(\lambda>0\),
\begin{equation}\label{all-groups}
 \PFR\quad\Longleftrightarrow\quad
 \exists\,\epsilon>0\quad\forall\,G\text{ finite abelian},
                         \quad\delta_G=0 .
\end{equation}
Indeed, under \PFR\ apply Theorem~\ref{law-pfr} to each cell
pair, average and use \eqref{parity-upper}. Conversely drop the
nonnegative reward \(\lambda P\) in the inequality for untagged
pairs and apply the same theorem. If \(\delta_G>0\), every
untagged optimizer has \(d>0\) by \eqref{law-log} and the Ruzsa
triangle inequality. In fact
\[
 (1-120\lambda)d<\epsilon(L(X)+L(Y))
                 \le C\epsilon d\log(2+2d).
\]
Thus such a pair must have \(d\ge\exp(c/\epsilon)\) for small
\(\epsilon\).

Keep the notation of Section~\ref{sec:walks} for an untagged
group optimizer. All costs are computed in \(G\). Put
\[
          \ell_i=L(S_i)+L(T_i)
             =L(\psi\widetilde S_i)+L(\psi\widetilde T_i).
\]
We compare the terminal distance in the presentation with the
cost after evaluation. We impose no upper bound on the largest
atom of either selected law.

\begin{theorem}\label{stopping}
Fix a sufficiently small absolute \(\lambda>0\).
For every \(\sigma>0\) take \(\epsilon>0\) sufficiently small
depending on \(\sigma,\lambda\). For every finite abelian group
and every untagged minimizer of the group problem, take any integer
\[
             k\ge C_\sigma(1+d)^{1+\sigma}.
\]
Then, uniformly as \(\epsilon\) decreases,
\begin{equation}\label{terminal}
                \lambda r+\epsilon\ell_{2k}\le\tfrac12 b_{2k}.
\end{equation}
Moreover a translate \(Z\) of \(Z_k\) satisfies
\(\KL(W_k\Vert Z)\le Cr+\zeta\), where \(\zeta>0\) is a
small absolute constant. The constants may depend on the fixed
rank price.
\end{theorem}

\subsection{Trimming one operand}

Fix \(\epsilon_{\max}>0\) so small that
\[
 \kappa=\log_2(1+\epsilon_{\max})
              <\frac{\min\{1,\sigma\}}{1+\sigma}.
\]
For \(0<\epsilon\le\epsilon_{\max}\), replacing \(\epsilon\)
by \(\epsilon_{\max}\) in the geometric sum in \eqref{growth-walk}
gives \(g_k\ll_\sigma d k^\kappa\). Since \(\kappa<1\), for
\(k\ge C_\sigma(1+d)^{1+\sigma}\) with \(C_\sigma\ge2\) we obtain
\[
 \frac{g_k}{k-1}\ll_\sigma d k^{\kappa-1}
 \le C_\sigma^{\kappa-1}(1+d)^{(1+\sigma)\kappa-\sigma}
 \le C_\sigma^{\kappa-1}.
\]
The exponent of \(1+d\) is negative. Increasing \(C_\sigma\)
therefore makes this ratio arbitrarily small uniformly in \(d\)
and \(\epsilon\).

We claim
\begin{equation}\label{deficit}
                    \log N(k)-H(W_k)\le Cr+\zeta .
\end{equation}
Indeed \(d(X,X)\le2d\) and \(|H(X)-h|\le d\). As in the
proof of \eqref{law-log}, the mean absolute deviation of
\(-\log p_X(X)\) from \(h\) is \(O(1+d)\). Condition just
the first \(X\) on an event of probability \(p_0\ge1/2\)
on which its conditional law has maximum at most
\(e^{-h+O(1+d)}\). The lifted law has the same atoms.
Write \(W_k^0\) for the resulting sum. Conditional on the
complement, if nonempty, its entropy is at least \(H(W_{k-1})\)
by independence. Therefore
\[
 H(W_k^0)\le H(W_k)+\frac{1-p_0}{p_0}
                (H(W_k)-H(W_{k-1}))
           \le H(W_k)+\frac{g_k}{k-1}.
\]
The increments decrease because the information about a fresh
summand decreases when more independent noise is added.

Apply Lemma~\ref{collision-heat} to the trimmed first step,
keeping the other \(k-1\) copies of \(\widetilde X\) unchanged.
It gives
\[
 e^{-H(W_k^0)}\le\|\cL(W_k^0)\|_2^2
       \le e^{Cr}/N(k)+e^{-c_2(k-1)-h+O(1+d)} .
\]
The ratio of the second term to the left side is at most
\(\exp(-c_2(k-1)+O(1+d)+g_k+g_k/(k-1))\).
Make this at most \(1-e^{-\zeta/2}\) and the entropy increment
at most \(\zeta/2\). This proves \eqref{deficit} with no
absolute additive loss other than \(\zeta\).

The trace of the free covariance of \(W_k\) equals \(kr\).
Some free site \(z_0\) of its support is within squared distance
\(kr\) of its mean. Take \(Z\) to be \(Z_k\) translated by
this site. Averaging the negative log density gives
\begin{equation}\label{terminal-kl}
 \KL(\psi W_k\Vert\psi Z)\le\KL(W_k\Vert Z)
 \le\log N(k)-H(W_k)+2r\le C'r+\zeta.
\end{equation}

\subsection{A pointwise form of Gaussian normalization}

\begin{lemma}\label{pointwise}
For any translated Gaussian image \(p\) on a finite group as
in Lemma~\ref{normalize}, of rank \(r\) and peak \(P_*\),
some \(a_*\in K_G\) satisfies simultaneously
\[
                a_*(x)\ge e^{-Cr}p(x)/\sqrt{P_*}\qquad(x\in G).
\]
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{normalize}, rescaling first
to the \(\rho\) convention. Keep every slice \(y\in\pi_{E^\perp}L\)
in that proof. For each slice its projected test \(a_y\) has
prefactor \(B^{-\rk L'}/\sqrt V\), with the translation and
real centre appropriate to this slice. At each physical site
and surviving parameter the omitted weights sum to at most
\(c^r/\delta(\Gamma)\). Dividing by \(|H|\rho(L)\) shows
pointwise that the contribution of the slice to \(p\) is at most
\[
 \rho(y)\frac{c^r B^{\rk L'}\sqrt V}{|H|\rho(L)\delta(\Gamma)}a_y
                  \le \rho(y)\frac{(cB)^r}{\sqrt V}a_y .
\]
Here \(\rho(L)\ge1/\delta(L)\). Average the \(a_y\) with weights
proportional to \(\rho(y)\), of total unnormalized mass at most
\(c^r\). The resulting mixture belongs to the closed convex hull.
Use \(1/V\le c^r P_*\) from \eqref{theta}. All factors are
one when \(r=0\).
\end{proof}

\subsection{Paying for rank and for the final law}

\begin{proof}[Conclusion of the proof of Theorem~\ref{stopping}]
Write \(p=\cL(\psi Z)\), \(P=\cL(\psi W_k)\),
\(P_*=\max p\). Testing with Lemma~\ref{pointwise} gives
\[
 L(P)\le\KL(P\Vert p)+\tfrac12(H(P)+\log P_*)+Cr.
\]
The translated and scaled form of \eqref{fibre} gives
\(-\log p(\psi x)\le-\log P_*+\|\bar x-z_0\|^2/k\)
for \(x\in H\) with free coordinate \(\bar x\).
Thus \(H(P)+\log P_*\le2r\). By \eqref{terminal-kl} and
reflection invariance, \(\ell_{2k}=2L(P)\le C'r+2\zeta\).

For \(r>0\) the parity of the free part of \(W_k\) has entropy
at least \(r\log2/4\) by Lemma~\ref{quotientfacts} and independence.
The sum and difference of independent free copies determine the
inputs and share that parity. Their mutual information is at most
\(3b_{2k}\), since the sum increment is at most \(b_{2k}\)
by projection and the difference increment at most \(2b_{2k}\)
by the triangle inequality through the reflected law.
Thus \(\lambda r\le b_{2k}/4\) for small absolute \(\lambda\),
and \(\epsilon\ell_{2k}\le b_{2k}/4\) for small \(\epsilon\).

If \(r=0\), set \(u=\log|T_0|-H(W_k)\le\zeta\).
For the density \(f\) of \(W_k\) relative to probability Haar
on \(T_0\) write \(D_0(f)=\int f\log f=u\).
We show that \(D_0(f*f)\ll u^2\).
Write \(f=(1-t)v+tv'\) with \(t=\int(f-2)_+\)
and \(v=\min(f,2)/(1-t)\), omitting \(v'\) if \(t=0\).
The function \(x\log x-x+1\) dominates a positive constant
times \((x-2)_++(\min(x,2)-1)^2\) on \([0,\infty)\).
Thus \(t=O(u)\), \(\|v-1\|_2^2=O(u)\), and
\(\|f-1\|_1^2=O(u)\) by Cauchy--Schwarz and the decomposition.
Consequently
\[
 D_0(v*f)\le\|(v-1)*(f-1)\|_2^2
          \le\|v-1\|_2^2\|f-1\|_1^2=O(u^2).
\]
Use convexity and \(D_0(v'*f)\le u\) to conclude.
Hence \(b_{2k}=u-D_0(f*f)\ge u/2\) for small \(\zeta\).
The subgroup test on \(\psi(T_0)\) and data processing give
\(\ell_{2k}\le\log|\psi(T_0)|-H(P)\le u\).
This proves \eqref{terminal} also when \(u=0\).
\end{proof}

\section{The cost of changing tests along the walk}\label{sec:signed}

\subsection{An inequality in the physical group}

Keep the untagged group optimizer. Write \(d_i=d(S_i,T_i)\) and
\(G_i^0=(H(S_i)+H(T_i))/2-h\). For \(i\ge2\) put
\[
 \mathcal R_i=T(U_i;S_i)+T(V_i;T_i)
       +\mathsf B(S_{i-1})+\mathsf B(T_{i-1})
       -\mathsf B(S_i)-\mathsf B(T_i).
\]
Here \(T(\cdot\,;\cdot)\) is the gap in \eqref{report-law}.
The first column contributes
\[
 \mathsf B(S_{i-1})+\mathsf B(U_i)-\mathsf B(S_i)
                              -\E\mathsf B(U_i\mid S_i).
\]
This is nonnegative by applying Theorem~\ref{law-chain} after
the invertible shear \((S_{i-1},U_i)\mapsto(S_i,U_i)\).
The same holds for the second column. In both expressions one
may replace \(\mathsf B\) by \(L\) since the entropies cancel.
Thus \(\mathcal R_i\) measures the saving from using separate tests on
the total and its conditional fibres.

The physical competitors of Lemma~\ref{retention} have sum of
mean costs \(\ell_{i-1}+\ell_1-\ell_i-\mathcal R_i\). Their mean distance
is therefore at least \(d+\epsilon(\ell_{i-1}-\ell_i-\mathcal R_i)\)
by optimality. Sum the physical form of \eqref{chain-exact} to get
\begin{equation}\label{physical}
             d_m-d+\epsilon(\ell_1-\ell_m)
                   \le\epsilon\sum_{i=2}^m \mathcal R_i .
\end{equation}
Moreover \eqref{report-law} gives
\[
 \sum_{i=2}^m \mathcal R_i=G_m^0+\ell_1-\ell_m
                     -\sum_{i=2}^m[J(U_i;S_i)+J(V_i;T_i)],
\]
since the sum of last-operand informations is \(2G_m^0\).
Let \(K_0\) be generated by all within-colour differences.
Up to translation the even totals converge to the uniform law
on \(K_0\). Indeed the transform of \(X-Y\) has modulus one
exactly on the annihilator of \(K_0\). The odd totals have the
same limit up to translation by adding one independent step.
The subgroup test gives zero cost on this limit. Hence
\[
       \ell_1-d/\epsilon\le\sum_{i\ge2}\mathcal R_i
                           \le\log|K_0|-h+\ell_1 .
\]
Even a bound \(\sum \mathcal R_i\le Cd\) would yield only
\(\epsilon\ell_1\le(1+C\epsilon)d\) by this argument.
The desired sign is \(\epsilon\ell_1\le d-\lambda r\).

\subsection{An exact identity in the presentation}

Use the lifted observations of Lemma~\ref{retention}. Put
\[
 \ell_i^c=\E L(U_i\mid\widetilde S_i)+\E L(V_i\mid\widetilde T_i)
\]
and define
\begin{align*}
 A_i&=\ell_{i-1}+\ell_1-\ell_i-\ell_i^c,\\
 E_i&=I(\widetilde U_i-\widetilde V_i;\widetilde S_i,\widetilde T_i
                       \mid\widetilde S_i-\widetilde T_i),\\
 F_i&=b_i^c-d-\epsilon(\ell_i^c-\ell_1).
\end{align*}
In particular \(F_i\ge0\) by optimality and retention of the
score. We make no sign assumption on \(A_i\). Several lifted
totals can evaluate to the same physical total, so the preceding
shear calculation for \(\mathcal R_i\) does not identify it with \(A_i\).

\begin{theorem}\label{account}
For every \(m\ge1\),
\begin{equation}\label{signed}
 \delta_G+b_m-\epsilon\ell_m-\lambda r
 =\epsilon\sum_{i=2}^m A_i-\sum_{i=2}^m(E_i+F_i).
\end{equation}
Fix \(\sigma,\lambda\) as in Theorem~\ref{stopping} and take
\(m=2\lceil C_\sigma(1+d)^{1+\sigma}\rceil\). Then \PFR\ is equivalent to the following
condition. There is a constant \(C\) such that for arbitrarily
small \(\epsilon>0\), on every finite abelian group one can
choose an untagged optimizer satisfying
\begin{equation}\label{remaining}
               \sum_{i=2}^m A_i\le C\left(b_m+\sum_{i=2}^m E_i\right).
\end{equation}
\end{theorem}
\begin{proof}
Substituting \eqref{chain-exact} gives
\(\epsilon A_i-E_i-F_i=b_i-b_{i-1}+\epsilon(\ell_{i-1}-\ell_i)\).
Telescope and use \(-\delta_G=d-\lambda r-\epsilon\ell_1\).
Now take \(\epsilon C<1/2\) in \eqref{remaining}. By
\eqref{terminal} the left side of \eqref{signed} is at least
\(\delta_G+b_m/2\), so \(\delta_G=0\) for every group.
Apply \eqref{all-groups}. Conversely under \PFR, point masses
minimize for all sufficiently small \(\epsilon\), making all
terms vanish.
\end{proof}

In particular failure of \PFR\ would give, for every sufficiently
small \(\epsilon\), a group on which every untagged optimizer
satisfies
\[
        \epsilon\sum_{i=2}^m A_i>
                    \tfrac12 b_m+\sum_{i=2}^m(E_i+F_i).
\]
At this even stopping time put \(k=m/2\). Summing
\(\ell_1-\ell_i^c\le G_i-G_{i-1}\) from \eqref{report-law}
and using \(G_1=0\) and \(G_m=g_k\) gives only
\[
 \sum_{i=2}^m A_i\le\ell_1-\ell_m+g_k .
\]
The comparison \eqref{remaining} is open. It asks how much
changing the Gaussian tests can save over the whole walk in
relation to the information in the two totals beyond their
difference.

\begingroup\raggedright

\endgroup
\end{document}